\documentclass[11pt,reqno,a4paper]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{ocean}{RGB}{0,102,166}
\definecolor{copper}{RGB}{186,70,12}
\usepackage[unicode,colorlinks,linkcolor=ocean,citecolor=ocean,urlcolor=ocean]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Minimum time and exact hitting in recurrent entry-exit dynamics},
 pdfauthor={Haibo Lu},pdfsubject={Optimal control of planar fast-slow systems}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\e}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\N}{\mathbb N}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\head}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\parthead}[1]{\par\noindent\textbf{(#1)}\enspace}
\title[Minimum time and exact hitting]{Minimum time and exact hitting in recurrent entry--exit dynamics}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{document}
\begin{abstract}
We study minimum time to a given height in planar fast--slow systems
with repeated delayed loss of stability and measurable control of
the slow drift. Under compactness and transversality hypotheses
we bound the passage count near optimality by elapsed time and
prove attainment for reachable heights in the singular problem and
for small $\e>0$. As $\e\downarrow0$, the minimum slow time converges
to the singular value if requiring a strictly higher peak preserves
that value. Otherwise this convergence holds exactly when the
singular optimal count remains feasible in the given family for
every sufficiently small $\e>0$. We give a scalar test.
At reachable singular heights the error is locally $O(\e)$ if every
optimizer overshoots or permits a larger exit on some passage.
Two polynomial systems with identical singular data have different
limits. In a smooth example the minimum time has two limit points.
\end{abstract}
\maketitle

\section{Introduction}

An orbit can remain close to a line of equilibria long after the line
has lost stability. In the singular limit, departure occurs when
expansion compensates for the contraction accumulated during approach
\cite[(1.1)--(1.4)]{DS}. If the fast orbit then returns to the
attracting side, slowing down on approach can save time by avoiding an
entire return. Borsotti, Kuehn and Sensi \cite{BKS} ask how to reach
a prescribed height in the least time, with the number of returns free.
We prove existence under compactness and transversality hypotheses and
determine when the singular minimum predicts the time to the exact height.

Consider the planar system of \cite[(88)]{BKS}
\begin{equation}\label{eq:system}
 \dot y=z h(y,z,\e)+\e g(y,z,\e,u),\qquad
 \dot z=z f(y,z,\e).
\end{equation}
The dot denotes differentiation in fast time $t$. From a fixed point
$p_0=(y_0,z_0)$ with $z_0>0$ we minimize the slow time $\tau=\e t$
to first reach $z=H$. Write $V_\e(H)$ for the infimum. We allow every Lebesgue
measurable time control in $I=[u_m,u_M]$ with $0<u_m<u_M$. It may
depend on $\e$ and there is no bound on its variation. We assume
\[
 F(y)=f(y,0,0),\qquad \sgn F(y)=\sgn y,\qquad G(y,u)=g(y,0,0,u)>0
\]
on an axial interval. The coefficients are $C^2$. We require
neither monotonicity in $u$ nor a factorization of $G$.

A fast arc at $\e=0$ means an orbit in $z>0$ completed by its
limiting endpoints on the axis. The axis itself is invariant.
Suppose $H$ lies above the entire forward arc from $p_0$ and that
this arc tends to $(-a,0)$, $a>0$. In the singular problem one
starts a slow passage at
$-x=-a$, choosing the control as a function of position. With time
density $v(y)=1/G(y,u(y))$, the exit $b>0$ and time are given by
\begin{equation}\label{eq:balance}
 \int_{-x}^b F(y)v(y)\dd y=0,\qquad T=\int_{-x}^b v(y)\dd y .
\end{equation}
The next fast arc starts at $(b,0)$, reaches a peak $Z(b)$ and returns
to $(-R(b),0)$ at zero slow cost. One can now repeat the passage with
$x=R(b)$. We assume transverse returns and enough room to complete
the passages before a hit (Definition~\ref{def:data}). Write $V(H)$
and $W(H)$ for the infima over finite chains reaching $Z(b)\ge H$
and $Z(b)>H$, respectively. These costs can differ when $H$ equals the largest peak attainable
in a given number of passages.

\head{The number of passages}
Borsotti, Kuehn and Sensi derive the balance and the extremal exits
for general $g$ in \cite[(93)--(98)]{BKS}. Their main theorem
and the single-passage optimization in (99)--(100) use $g=u\tilde g$. The largest exit at each step
decides reachability and the least passage count
\cite[Theorem~1(iv)]{BKS}. For existence, Theorem~1(v.1) of
\cite{BKS} treats bounded counts. Part~(v.2) assumes that a sufficiently
short passage rules out near optimality. Lemma~4 there proves such an
estimate for a particular model, and the discussion after (108)
leaves the general case open. In fact infinitely many returns can
have finite total time \cite[Appendix~A]{BKS}.

Theorem~\ref{th:cut} gives a lower bound on each passage of a
nearly optimal chain stopped at its first hit. If $D(a)$ is the smallest
exit from $-a$ and $\ell=1/\max_{u\in I}G(\cdot,u)$, then
\[
 \text{total time}<V(H)+\int_0^{D(a)}\ell
 \quad\Longrightarrow\quad T\ge\int_{-a}^{D(a)}\ell
 \quad\text{on every passage}.
\]
This reduces the minimum to finitely many compact problems. We join
two passages at equal accumulated growth. For $\e>0$ we instead
find two visits to the same planar state and delete the intervening
trajectory. This yields a uniform saving, a scalar reachability test
and attainment whenever reachable (Theorem~\ref{th:actual}).

\head{The exact height}
The approximation in \cite[Theorem~1(vi) and Remark~9]{BKS} allows
a height error of order $\e|\log\e|$. We compare controls at the same
positions between two crossings of a fixed section. With its endpoints
labelled by fast orbits, the errors in time and exit label are
$O(\e)$ uniformly over the controls. Theorem~\ref{th:compare} gives
\begin{equation}\label{eq:overview}
 V(H)\le\liminf_{\e\downarrow0}V_\e(H)
 \le\limsup_{\e\downarrow0}V_\e(H)\le W(H).
\end{equation}
A lowering of the target by $C\e$ with sufficiently large fixed $C$
recovers any finite $V(H)$ in the limit.

If $V(H)<W(H)$, every singular optimum takes the largest possible
exit on every passage and reaches $H$ exactly on the same passage $k$.
By Corollary~\ref{co:criterion}, $V_\e(H)\to V(H)$ precisely when
the actual system can reach $H$ in $k$ passages for every sufficiently
small $\e>0$. Given the fast arcs, this test uses scalar differential
equations. Theorem~\ref{th:select} also estimates the value when the
test fails.

For example, take $p_0=(0,1/2)$, $H=5/8$ and
\[
 \dot y=-z+\e u\,m(y,z),\qquad \dot z=zy,\qquad 1\le u\le5/4.
\]
Changing $m$ from $1$ to $1-yz+y^2z^2$ preserves the entire singular
problem. Theorem~\ref{th:pair} shows that the exact minimum times
tend to $V(H)$ in the first system and to $W(H)>V(H)$ in the second.
The optimal count for small $\e$ changes from one to two.
By Proposition~\ref{pr:test} even the full Taylor expansion in $\e$
of smooth coefficients can fail to decide convergence.

At reachable singular heights where every optimizer either exceeds
the target or has a nonmaximal exit, the error is locally uniformly
$O(\e)$ by Corollary~\ref{co:rates}. In the example with $m=1$, the
singular optimizer takes the largest exit on its only passage and
the peak equals $H$. Even though one passage still suffices, the
error is of order $\sqrt{\e}$ by Proposition~\ref{pr:gain} with
$F(y)=y$. When the minimum times have a finite limit,
Proposition~\ref{pr:strategy} describes subsequential limits of
the passage endpoints and weak star limits of the spatial time
densities along nearly optimal paths.

\head{Related problems}
Passage times and delayed exit for prescribed dynamics have been
studied near planar turning points \cite{DD,DS,Hsu,AS} and in the
construction of relaxation oscillations in higher dimension \cite{HR}.
For feedback stabilization of canard cycles see \cite{JK}, and for
viscosity methods in singularly perturbed control see \cite{AB}.
Here the growth accumulated in \eqref{eq:balance} determines the next
fast excursion, and the terminal condition can distinguish two
excursions with arbitrarily close peaks. Our deletion argument uses
planar separation.

\head{Organization}
Section~\ref{sec:singular} bounds the count and identifies the
equalities that can separate $V$ and $W$. Section~\ref{sec:dynamics}
constructs the comparison trajectories for \eqref{eq:system}.
Section~\ref{sec:limits} uses them to compare minimum times and
recover limiting densities. Section~\ref{sec:contact} computes the
effect of losing or retaining a maximal peak. In
Section~\ref{sec:tie} we show that the optimal singular slow strategy
up to first hit need not be unique in the regime left open in
\cite[Section~4.2.3]{BKS}. One and two passages can both minimize
time at a height where the singular value is locally Lipschitz.
For each sufficiently small $\e>0$, Theorem~\ref{th:tie} gives
a nearby height at which both counts are optimal.

\head{Conventions and notation}
All costs use slow time. Controls and densities are identified up to
null sets on their intervals. An empty minimum or infimum is $+\infty$,
and $\N=\{1,2,\ldots\}$. Integrals with omitted variable use the axial
coordinate. Constants denoted by $c,C$ may change from line to line.


\section{Finite minimization and equality at a peak}\label{sec:singular}

We reduce the singular problem to endpoints of passages. We first
establish the order of the fast returns, then show why a failure to
advance along the ordered entries costs a fixed amount of time.
This will also allow us to compare closed and strict targets.

\subsection{Return arcs and admissible exits}
In $z>0$, division of the fast vector field at $\e=0$ by $z$ gives
$X=(h(\cdot,\cdot,0),f(\cdot,\cdot,0))$. Its orbits keep their
orientation and can reach a transverse endpoint in finite parameter
time. On the axis put
\[
 \ell(y)=1/\max_{u\in I}G(y,u),\qquad
 L(y)=1/\min_{u\in I}G(y,u),\qquad d=L-\ell .
\]
We specify the part of the plane needed before a successful excursion.

\begin{definition}\label{def:data}
Fix $p_0=(y_0,z_0)$ with $z_0>0$ and numbers $A_*,B_*>0$.
Throughout the paper we assume the following conditions unless stated
otherwise.
\begin{enumerate}
\item The forward $X$-arc from $p_0$ first meets the axis at $(-a,0)$
with $a>0$. Denote its largest height by $Z_0$. For $0<b\le B_*$
the $X$-arc $\Gamma_b$ from $(b,0)$ first returns at $(-R(b),0)$,
with $R(b)>0$, $F(-R(b))<0$ and $z>0$ in the interior. All these
arcs have finite parameter time. Set $Z(b)=\max_{\Gamma_b}z$.
\item On $[-A_*,B_*]$, $\sgn F(y)=\sgn y$ and $G(y,u)>0$ for
$u\in I$. The coefficients in \eqref{eq:system} are $C^2$ on
neighborhoods of the axial interval and the stated arcs, including
endpoints, for parameters near zero and $u\in I$. There are no
additional path constraints.
\item The height $H=Z(\beta)>Z_0$ satisfies $0<\beta<B_*$ and
\begin{equation}\label{eq:room}
 \max(a,R(\beta))< A_*,\qquad
 \int_{-A_*}^0(-F)L<\int_0^{B_*} F\ell .
\end{equation}
\end{enumerate}
\end{definition}

We will need quantitative order even when a single fast arc has
several highest points.

\begin{lemma}\label{le:arcs}
$R$ is $C^2$ with $R'>0$. Both $R$ and $Z$ are strictly increasing
and bi-Lipschitz on compact positive subintervals.
\end{lemma}
\begin{proof}
Each arc is simple by uniqueness and bounds a Jordan domain with
its segment of the axis. A smaller positive start lies on the
interior of that segment. The corresponding arc enters the domain,
cannot meet the outer arc by backward uniqueness, and returns inside
the segment by transversality. Its highest point is interior to the
outer domain, so the heights increase strictly.

Parametrize the arcs by $\mathcal P(b,s)=(Y(b,s),Q(b,s))$ using
$X$-time divided by the return time, $0\le s\le1$. The return time
is locally $C^2$ by transversality. The determinant
$\det(\mathcal P_b,\mathcal P_s)$ is positive at the start by $F(b)>0$
and stays positive by the flow derivative. Rescaling time adds only a
tangential term to the first column and a positive factor to the
second. At return this gives $R'(b)>0$. At a highest point the tangent
is horizontal and points left since the interior lies to the left of
the oriented arc. Hence $Q_b>0$ there. On any compact family $Q_b$ is
bounded below by a positive constant in a neighborhood of all maximizing
pairs. For a small increase in $b$ evaluate at an old maximizing phase
for the lower bound on the increase in $Z$, and use bounded $Q_b$ for
the upper bound. Subdivision gives both bounds on the interval.
\end{proof}

Every measurable $\ell\le v\le L$ can be realized as $1/G(y,u(y))$
since $I$ is an interval. Choose the least realizing $u$. The event
$u\le c$, for $c\in I$, is given by
$\min_{u_m\le s\le c}|G(y,s)-1/v(y)|=0$. The minimum is the infimum
over a countable dense subset, so the choice is measurable. We use
the same argument for continuous functions of a control with other
measurable arguments. The clock $\int_{-x}^y v$ is bi-Lipschitz,
so passing between spatial and time controls preserves null sets.

\begin{definition}\label{def:chain}
A passage with input $0<x\le A_*$ runs from $-x$ to an exit
$0<b\le B_*$. It has a measurable density $\ell\le v\le L$ satisfying
\eqref{eq:balance}. By the signs of $F$, the accumulated growth
$w(y)=\int_{-x}^y Fv$ is negative for $-x<y<b$ and $b$ is its first
positive zero. Write $C(x,b)$ for the infimum of the times for this
pair. A chain consists of passages linked by zero-time returns
\begin{equation}\label{eq:chain}
 x_0=a,\qquad -x_{i-1}\longrightarrow b_i,\qquad x_i=R(b_i)
 \quad(1\le i\le n).
\end{equation}
Its endpoint list is $(x_0,b_1,x_1,\ldots,b_n,x_n)$. We minimize
the sum of passage times over finite chains stopped at the first
$b_i\ge\beta$ for $V(H)$ and at the first $b_i>\beta$ for $W(H)$.
The count includes the terminal passage. The label $x_n$ refers to
the continued arc and need not be an admissible input.
\end{definition}

For $0<x\le A_*$ and $0\le b\le B_*$, put $v^{(0)}=\ell$, $v^{(1)}=L$
and
\begin{align}
 N_j(x)&=\int_{-x}^0(-F)v^{(j)},\qquad P_j(b)=\int_0^b Fv^{(j)}\quad(j=0,1),
 \label{eq:masses}\\
 D(x)&=P_1^{-1}(N_0(x)),\qquad
 B(x)=P_0^{-1}(N_1(x)),\qquad \Phi=R\circ B .
 \label{eq:range}
\end{align}
In \eqref{eq:balance} the negative and positive masses range over
$[N_0(x),N_1(x)]$ and $[P_0(b),P_1(b)]$ by interpolation. These
intervals intersect exactly when
$D(x)\le b\le B(x)$. By \eqref{eq:room},
$N_1(x)<P_0(B_*)$, so both inverses in \eqref{eq:range} exist
and each measurable $\ell\le v\le L$ on $[-x,B_*]$ gives a unique
positive zero before $B_*$.
After a miss under either rule the next input is at most
$R(\beta)<A_*$. Both exit bounds are $C^1$ with positive derivative
for $0<x\le A_*$. At $B(x)$ the only density is
\begin{equation}\label{eq:maxv}
 v^*(y)=L(y)\quad(y<0),\qquad v^*(y)=\ell(y)\quad(y>0),
\end{equation}
since one must attain both $N_1$ and $P_0$.

For a prescribed exit it is cheapest to add time where it changes
the growth most. The possibility of freedom on a level of $F$ for
multiplicative control is noted in \cite[after (100)]{BKS}. We give
the equality conditions for general speeds.

\begin{proposition}\label{pr:threshold}
For a feasible pair let $\Delta=P_0(b)-N_0(x)$. If $\Delta=0$,
only $\ell$ minimizes time. Otherwise let $J_0=[-x,0]$ if
$\Delta>0$ and $J_0=[0,b]$ if $\Delta<0$. On $J_0$ use the measure
$\dd\nu=|F|d\dd y$ and choose $\theta\ge0$ with
\begin{equation}\label{eq:threshold}
 \nu\{|F|>\theta\}\le|\Delta|\le\nu\{|F|\ge\theta\}.
\end{equation}
All minimizers equal $\ell$ off $J_0$ and $\ell+d\alpha$ on $J_0$,
where $0\le\alpha\le1$, $\int\alpha\dd\nu=|\Delta|$, and $\alpha$
equals $1$ above and $0$ below the level $\theta$ of $|F|$,
$\nu$-almost everywhere. The minimizing density is nonunique exactly
when both inequalities in \eqref{eq:threshold} are strict.
\end{proposition}
\begin{proof}
If increments over $\ell$ contribute positive $|F|$-mass on both
sides, scale them down by removing the same mass on each side.
This saves time at fixed balance. On the remaining side we minimize
$\int \alpha/|F|\dd\nu$ with prescribed mass, the bathtub principle
\cite[Theorem~1.14]{LL}. One-sided limits of the distribution give
\eqref{eq:threshold}. With that threshold, the required mass on $\{|F|=\theta\}$ can be
supplied by a constant fraction of the available density.
When $\theta>0$, multiply the difference of any competitor and this
choice by $1/|F|-1/\theta$. The product is nonnegative and equality
off the level requires agreement. At $\theta=0$ all mass is needed.
Since $\nu$ is nonatomic, only a partial level admits different
densities.
\end{proof}

For a fixed density the realizing control is unique precisely when
$\{u\in I:G(y,u)=1/v(y)\}$ is a singleton almost everywhere.
Otherwise the least and greatest measurable selections differ on
a set of positive measure.

\subsection{A lower bound on passage times near the minimum}
To compare costs across counts, we allow equality at intermediate
peaks when taking limits. Set $x_H=R(\beta)$ and let
$\mathcal C_n(H)$ be the endpoint lists \eqref{eq:chain} satisfying
\begin{equation}\label{eq:lists}
 D(x_{i-1})\le b_i\le B(x_{i-1}),\qquad b_i\le\beta\ (i<n),\qquad
 b_n\ge\beta.
\end{equation}
For fixed $n$ these sets are compact. Indeed each input is at most $\max(a,x_H)$,
and finitely many iterations of $R\circ D$ give positive lower
bounds. The cost $C$ is lower semicontinuous on the feasible graph.
Extend minimizing densities by $\ell$ to $[-A_*,B_*]$ and pass to
a weak star subsequence in $L^\infty$ along converging endpoints.
The box is weak star closed. Integrals of $v$ and $Fv$ converge also
on moving intervals by uniform boundedness, so the limit is feasible
with the limiting cost.

The next result gives the required bound on $n$. The iteration
for the least count is the extremal construction of
\cite[Theorem~1(iv)]{BKS}, here with the speed range in
\eqref{eq:range}.

\begin{theorem}\label{th:cut}
Under Definition~\ref{def:data}, start at $a$ and test
$B(x)\ge\beta$ before each update $x\mapsto\Phi(x)$.
\begin{enumerate}
\item The first success gives the least possible count. After a
first miss the target is reachable exactly when $a<x_H$ and
$\Phi(x)>x$ throughout $[a,x_H]$.
\item Put
\begin{equation}\label{eq:saving}
 c_*=\int_0^{D(a)}\ell,\qquad c_0=\int_{-a}^{D(a)}\ell .
\end{equation}
Consider a chain of $n\ge1$ passages with densities $v_i$ and
times $T_i$, $1\le i\le n$.
Suppose it stops at the first $b_i\ge\beta$ and $\sum_iT_i<V(H)+c_*$,
or it stops at the first $b_i>\beta$ and $\sum_iT_i<W(H)+c_*$.
Under either hypothesis
\[
 x_{i-1}<x_i\quad(1\le i<n),\qquad T_i\ge c_0\quad(1\le i\le n).
\]
\item Given any successful cost $U$ for the closed target,
\begin{equation}\label{eq:finite}
 V(H)=\min_{1\le n\le\lfloor U/c_0\rfloor}\ \min_{\mathcal C_n(H)}
         \sum_{i=1}^n C(x_{i-1},b_i).
\end{equation}
All minimizing lists stop at their first hit.
\end{enumerate}
\end{theorem}
\begin{proof}
\parthead{1}
The iteration dominates every successive exit and return by
monotonicity. A nonincreasing first step precludes any larger peak.
After a miss we have $\Phi(a)<x_H$. If $a<x_H$ and $\Phi(s)\le s$
at some $s\in[a,x_H]$, an iteration starting below $s$ stays strictly
below $s$, and one starting at $s$ cannot advance. If $a<x_H$ and
$\Phi(x)>x$ on $[a,x_H]$, the minimum increment there is positive
and a finite step reaches $x_H$ or beyond.

\parthead{2}
Under either hypothesis suppose there is a first index $i<n$ with
$x_i\le x_{i-1}$. Take the first $j>i$ with $x_j\ge\min(x_{i-1},x_H)$. Such a $j$ exists
since $x_n\ge x_H$. As $x_i\le x_H$ we have
$x_{j-1}\le x_{i-1}$ and $b_j\ge b_i$. The accumulated growths on
the two passages satisfy
\[
 w_i(-x_{j-1})\le0=w_j(-x_{j-1}),\qquad w_i(b_i)=0\ge w_j(b_i).
\]
At a point of equality join the prefix of passage $i$ to the suffix
of passage $j$. This is one balanced passage to $b_j$. The discarded
suffix and prefix together cover $[-x_{j-1},b_i]$, so even without
counting intermediate passages we save at least $c_*$ since
$b_i\ge D(x_{i-1})\ge D(a)$. The new chain still stops at the
first success under the chosen rule. Its cost would be below the
corresponding infimum.

Thus the inputs increase strictly for $n>1$. For every $n\ge1$ we
now have $x_{i-1}\ge a$ and $b_i\ge D(a)$ on each passage. Integrating
$v_i\ge\ell$ gives $T_i\ge c_0$.

\parthead{3}
If $U=V(H)$, the successful chain already satisfies the cutoff by
(2). Otherwise use a minimizing sequence eventually below both $U$
and $V(H)+c_*$. Compactness and lower semicontinuity give a minimum
in \eqref{eq:finite}. Any earlier equality would permit truncation
at strictly lower cost.
\end{proof}

The near-optimality qualification and the completion margin cannot
simply be dropped.

\head{Summable returns}
A nonhitting infinite chain has finite time exactly when
$\sum_i(x_{i-1}+b_i)<\infty$, by the positive bounds on the densities.
Its peaks then tend to $Z(0+)<H$. Such a chain exists precisely when
iteration of $D$ followed by $R$ never hits and has this finite sum,
since its endpoints are componentwise minimal. For $h=-1$, $f=y$,
$g=u\in[1,k^2]$, $k>1$, we have $R(b)=b$, $Z(b)=b^2/2$,
$D(x)=x/k$ and $B(x)=kx$. Take $p_0=(0,a^2/2)$ and $\beta=ka$.
After $j$ smallest exits, $j+1$ largest exits give a first hit.
The two extreme exits from $x$ cost $x/k^2+x/k$ and $x+x/k$,
respectively. Geometric summation bounds the total independently
of $j$ although the counts diverge. By Theorem~\ref{th:cut}(2) these paths for $j>0$
stay a fixed distance above the minimum. For instance, with
$a=1$, $k=2$ and $j=3$, the third passage runs from $-1/4$ to $1/8$.
It costs $1/16+1/8=3/16<c_0=3/8$, whereas the chain costs $33/8$
and $V(H)+c_*\le 3/2+1/8$.

\head{Failure of completion}
Here we allow passages on the whole axis without the margins
\eqref{eq:room}. Replace the speed by $G=u e^y$, $1\le u\le2$,
keeping $h=-1$ and $f=y$. Take $a>1$ with
$N_0(a)=((a-1)e^a+1)/2=3/4$, $p_0=(-a/2,3a^2/8)$ and $\beta=a$.
Now $P_0(\infty)=1/2$, $P_1(\infty)=1$ and
$P_1(a)=1-(1+a)e^{-a}<3/4$ since $a<3/2$. Every completed passage
from $a$ hits, with $a<D(a)\le b<\infty$. For $b>D(a)$,
Proposition~\ref{pr:threshold} gives $v=L$ on $[\theta,b]$ and
$v=\ell$ elsewhere, $0<\theta<b$. Differentiating
$\int_0^\theta y\ell+\int_\theta^b yL=3/4$ gives
$\theta d(\theta)\theta'(b)=bL(b)$ and
$C_b(a,b)=L(b)(1-b/\theta)<0$. As $b\downarrow D(a)$ we have
$\theta\to0$ and the costs converge to $C(a,D(a))$.
Thus no finite exit attains the infimum when the second margin in
\eqref{eq:room} is lost in this example.

\subsection{Approximating equality by strict hits}
The count bound also applies to minimizing sequences for the strict
target. We determine the appropriate closed lists for computing its
infimum. This distinction is needed even when all peak heights are
smooth functions of their starting points.

\begin{definition}\label{def:forced}
A list is \emph{saturated} if every exit is $B(x_{i-1})$.
Set
\[
 \mathcal E(H)=\{n\in\N:\text{a saturated list in }\mathcal C_n(H)
                 \text{ ends at }b_n=\beta\}.
\]
For $n\in\mathcal E(H)$ let $S_n$ be the sum of the passage costs
$C(x_{i-1},b_i)$ on that saturated list.
\end{definition}

For each $n\in\mathcal E(H)$ the set $\mathcal C_n(H)$ consists of
this single endpoint list. Any smaller exit would give a smaller
last exit by strict order. Every realization of the list uses
\eqref{eq:maxv} on every passage. If the first maximal
hit is absent or strict, $\mathcal E(H)$ is empty. At a first maximal
equality on passage $k$, it is $\{k\}$ unless $\Phi(a)=a$. Indeed a
strictly increasing iteration continues past equality to a strict
hit. A decreasing iteration with a first hit must hit on its first
step, after which all peaks are smaller. At a fixed point with
equality we have $\mathcal E(H)=\N$ and $S_n=n S_1$.

An exit below its upper bound permits a small increase of the last
peak, even several returns later.

\begin{lemma}\label{le:slack}
Suppose a list in $\mathcal C_n(H)$ has $b_n=\beta$ and
$b_j<B(x_{j-1})$ for some $j$. Consider nearby lists
\eqref{eq:chain} with $D(x_{i-1})\le b_i\le B(x_{i-1})$, without
a height restriction. Uniformly for all such lists and all realizing
densities, we can increase the last exit by at least $\eta$ at
additional cost at most $C\eta$ for small $\eta>0$. All endpoints
move by $O(\eta)$. We allow continuation past earlier hits.
\end{lemma}
\begin{proof}
Extend the densities arbitrarily within the box. On passage $j$
use $(1-t)v_j+t v^*$ with $t>0$ small. At the old exit the balance
is now $-t(N_1(x_{j-1})-P_0(b_j))$, with the factor in parentheses
uniformly positive. The new exit increases by an amount between
$ct$ and $Ct$ by the two positive bounds on $Fv$ near $b_j$.
Use the unchanged spatial densities later. For a positive input
increment $s$ the added negative mass lies between $cs$ and $Cs$
locally. The exit and return increments satisfy bounds of the same
form by positivity away from zero and Lemma~\ref{le:arcs}.
The margins \eqref{eq:room} suffice through the fixed list.
Only one density was changed and all are bounded, so the cost changes
by $O(t)$. Take $t$ a sufficiently large fixed multiple of $\eta$.
\end{proof}

Consequently
\begin{align}
 W(H)&=\inf_{n\notin\mathcal E(H)}
        \ \min_{\mathcal C_n(H)}\sum_{i=1}^n C(x_{i-1},b_i),
 \label{eq:strict}\\
 V(H)&=\min\{W(H),\inf_{n\in\mathcal E(H)}S_n\}.
 \label{eq:closed}
\end{align}
Every strict first hit occurs among the lists in \eqref{eq:strict},
since a count in $\mathcal E(H)$ permits only terminal equality.
Conversely, a terminal equality there can be made strict at arbitrarily
small cost by Lemma~\ref{le:slack}, with truncation if needed.
If $W(H)<\infty$, the outer infimum is attained in
\eqref{eq:strict} by compactness at bounded count. Indeed for any
strictly successful cost $U$ a strict minimizing sequence eventually
has $n\le (U+1)/c_0$ by Theorem~\ref{th:cut}(2). This gives a minimum
over closed lists even if no strict hit attains $W(H)$.

Every minimizing list in \eqref{eq:strict} at finite cost has
$x_0\le\cdots\le x_{n-1}$. Approximate it by the strict paths just
constructed. Truncation at an earlier strict hit along a subsequence
would save a positive limiting time and contradict the infimum.
Thus Theorem~\ref{th:cut}(2) applies before passage to the limit.
If $V(H)<W(H)$ then \eqref{eq:closed} requires a count in
$\mathcal E(H)$. Since $S_n=nS_1$ when $\mathcal E(H)=\N$, the
first maximal equality gives the unique optimal list and densities
in every gap case.


\section{Exact reachability and existence for positive parameter}\label{sec:dynamics}

At positive $\e$ we must control the motion on both sides of a
section and justify a bound on the number of crossings. We first
compare passages with \eqref{eq:balance} on a compact interval of
entries away from zero. Then we show that any successful trajectory
leaving this regime admits a deletion of uniformly positive duration.
The estimates are uniform over the time controls in \eqref{eq:system}
and over heights $H'$ in a fixed small neighborhood of $H$.

\subsection{Spatial control at a fixed section}
Let $K=[a_-,A_*]$ with $0<a_-<\min(a,x_H)/2$. Choose a compact
interval $J\subset(0,B_*)$ containing $\beta$ and all singular exits
from $K$ in its interior. By transversality and compactness, for
small fixed $\delta>0$ each $\Gamma_b$, $b\in J$, crosses $z=\delta$
just twice, once near each end. The initial arc crosses only on descent.
We take $\delta<\min(z_0,H')$ and allow a small enlargement of $J$.

At an upcrossing near the positive end, trace the local $X$-orbit
back to $(b,0)$ and use $b$ as the label. At a downcrossing near
the negative end, follow the orbit to $(-x,0)$ and use $x$.
These feet refer to $X$ even at positive $\e$. We call the
motion below the section from a downcrossing to an upcrossing a
\emph{passage} and the subsequent motion above it to the next
downcrossing a \emph{pulse}. For an upcrossing with label in $J$
we measure the peak and return label on the complete pulse. If a hit
intervenes, we continue to the downcrossing with any admissible
control for these measurements (Proposition~\ref{pr:exact}). The
cost ends at the first hit.

Near the ends of a passage use the signed foot $\xi=\chi(y,z)$,
obtained by integrating $\mathrm dy/\mathrm dz=h(y,z,0)/f(y,z,0)$
to the axis. Choose $\sigma>0$ small with
$6\sigma<\min(a_-,\min J,\min_J R,R(D(a/2))/2)$.
On the axial interval with a small open margin use the foot for
$|y|\ge2\sigma$ and a smooth cutoff to $\chi=y$ on $|y|\le\sigma$.
Farther ends of pulses need only their local foot, defined by
$F(-R(b))<0$. For fixed $\sigma$ the flow and its derivative give
\begin{equation}\label{eq:foot}
 \chi=y+O(z),\quad \chi_y=1+O(z),\quad
 \nabla\chi\cdot X=0\quad (|y|\ge2\sigma).
\end{equation}
Decrease $\delta$ after choosing $\sigma$ so that $\chi_y>0$ and
$|\chi-y|<\sigma/2$.
Writing $y$ in terms of $(\xi,z)$, we obtain
\begin{align}
 p_\e=\frac{\mathrm d\xi}{\mathrm d\tau}
  &=\chi_y g+\frac z\e(\chi_y h+\chi_z f),\qquad
   w=\e\log(z/\delta),\label{eq:p}\\
 \frac{\mathrm dw}{\mathrm d\xi}&=\frac{f}{p_\e},\qquad
 \frac{\mathrm d\tau}{\mathrm d\xi}=\frac1{p_\e}
 \quad\text{where }p_\e>0 .\label{eq:slow}
\end{align}
On the axial interval, for $|\xi|\ge3\sigma$ and $0\le z\le\delta$
the cancellation in
\eqref{eq:foot} gives, uniformly in $u$,
\begin{equation}\label{eq:end}
 p_\e=G(\xi,u)+O(z+\e),\qquad f=F(\xi)+O(z+\e).
\end{equation}
For $|\xi|\le3\sigma$ both errors are $O(\e)$ if $z\le\e^2$.

\begin{lemma}\label{le:pass}
For sufficiently small $\e>0$, every passage starting at $x\in K$
has $0<c\le p_\e\le C$ and exits at $b\in J$. Controls can be
prescribed measurably in time or in $\xi$. With
$v(\xi)=1/G(\xi,u(\xi))$, uniformly up to exit,
\begin{equation}\label{eq:pass}
 \left|w(\xi)-\int_{-x}^\xi Fv\right|
 +\left|\tau(\xi)-\tau(-x)-\int_{-x}^\xi v\right|\le C\e .
\end{equation}
The exit and duration differ by $O(\e)$ from those of
\eqref{eq:balance} with the same spatial control, extended as needed.
An $O(\e)$ change of input within $K$ preserves this estimate.
\end{lemma}
\begin{proof}
On the two ends \eqref{eq:end} gives the speed bounds, and $f/p_\e$
has the sign of $\xi$ and modulus bounded below. Thus on the left
$z\le\delta\exp(-c(\xi+x)/\e)$. The loss in $w$ on
$[-a_-,-a_-/2]$ alone exceeds a fixed $\lambda>0$ independent of
further reductions of $\sigma$ with $\delta$ adjusted afterwards.

In the center, while $z\le\e^2$, the speed bounds still hold, and
$|f/p_\e|$ is bounded by a constant independent of $\sigma$ for
sufficiently small $\e$ by positivity of $G$. Choose $6\sigma$
times that constant smaller than $\lambda/2$. By continuation
$w\le-\lambda/2$ in the center and hence $z<\e^2$. On any right
portion up to $\xi_1$ before or at return,
$z(\xi)\le\delta\exp(-c(\xi_1-\xi)/\e)$. Consequently
$\int z\dd\xi=O(\e)$ on the ends, which gives \eqref{eq:pass} by
integration of \eqref{eq:slow} as far as the solution continues.

Without a return by $B_*$ we would have $w(B_*)>0$ by
\eqref{eq:room} and \eqref{eq:pass}. The returning zero and the
singular zero are both to the right of $3\sigma$, where $Fv$ is
bounded below. Thus they differ by $O(\e)$ and the former is interior
to $J$. The same lower bound gives Lipschitz dependence of the
singular zero on the input with the extended density fixed. Bounded
densities give the time estimate.

For a spatial control, \eqref{eq:slow} with $z=\delta e^{w/\e}$ is
a scalar Carath\'eodory equation for $w$, locally Lipschitz in $w$
for fixed $\e$ in the regions used above. The second equation gives
a bi-Lipschitz change to time. The converse follows along any
time-controlled solution from the same speed bounds.
\end{proof}

The estimate \eqref{eq:pass} includes the slow time near both ends. For instance, $z=\e^2$ is one choice of moving section in
\cite[(90)--(96)]{BKS}. Keeping only the time between its two
crossings would omit
\[
 \e\log(\delta/\e^2)\left(\frac1{|F(-x)|}+\frac1{F(b)}\right)+O(\e).
\]
Indeed $|\Delta w|=\e\log(\delta/\e^2)$ at each end and
$\mathrm dw/\mathrm d\tau=f$. Each omitted interval has length
$O(\e|\log\e|)$ in $\xi$. Replacing $f$ by its axial endpoint value
costs $O(\e^2|\log\e|^2+\int z\dd\tau)=O(\e)$ by \eqref{eq:end}.

\subsection{Maximal exits and peaks}
Even above the section the horizontal component contains $\e g$.
We optimize the crossing label there as well. The same control
attains the largest peak and the largest next entry, a fact needed
to decide reachability without comparing entire histories.

\begin{proposition}\label{pr:exact}
For small $\e>0$ the largest exit $B_\e(x)$ from $x\in K$ is attained.
From $b\in J$ the largest return label $R_\e(b)$ and the largest peak
$Z_\e(b)$ are jointly attained. These maps are continuous and strictly
increasing, with
\begin{equation}\label{eq:maps}
 B_\e=B+O(\e),\qquad R_\e=R+O(\e),\qquad Z_\e=Z+O(\e).
\end{equation}
$R_\e,Z_\e$ are uniformly bi-Lipschitz on $J$. Every complete pulse
from $b\in J$ is simple. Its return label $\hat x$ and maximum
height $\widehat Z$ satisfy
\[
 |\hat x-R(b)|+|\widehat Z-Z(b)|\le C\e
\]
uniformly over the controls. The initial motion ends at $a+O(\e)$
with an attainable largest label $a_\e$. The initial motion and each
complete pulse take $O(1)$ fast time, hence $O(\e)$ slow time.
\end{proposition}
\begin{proof}
We use two scalar comparisons, with the label on a pulse allowed to
vary along the motion.

\head{Step 1. Below the section}
From $w(-x)=0$ solve
\begin{equation}\label{eq:min}
 w'=\min_{u\in I} f/p_\e,\qquad z=\delta e^{w/\e}
\end{equation}
in \eqref{eq:slow}. The right side is locally Lipschitz in $w$ for
fixed $\e$ since the bound before minimization is uniform in $u$.
Measurable selection realizes the minimum. By scalar comparison
(Gronwall's inequality on the positive part of a difference) its
solution stays below every competitor through the earlier exit. It
therefore exits last. A larger input gives a strictly negative value
at the smaller input's starting position. Uniqueness in both directions
keeps the solutions strictly ordered up to the earlier return, which
is transverse. This proves strict increase and continuity of $B_\e$.
Lemma~\ref{le:pass} applied first to \eqref{eq:min} and then to a
control realizing \eqref{eq:maxv} gives the first estimate
in \eqref{eq:maps}.

\head{Step 2. Above the section}
Use the strip $\mathcal P(b,s)=(Y,Q)$ of Lemma~\ref{le:arcs},
now with $X$-time normalized between the two section crossings.
On a slightly enlarged interval of $b$ it is injective with positive
determinant as before. Let $p$ be its varying orbit label. In fast
time the equations take the form
\begin{equation}\label{eq:strip}
 \dot p=\e A_\e(p,s,u),\qquad
 \dot s=D_0(p,s)+\e E_\e(p,s,u),
\end{equation}
where $D_0$ is $Q$ divided by the $X$-time between crossings.
It is bounded away from zero. The other coefficients are bounded
and uniformly Lipschitz in $p$ by $C^2$ regularity, since the
difference of the original fields is divided by $\e$.
Thus $s$ increases to $1$ in bounded fast time, $p=b+O(\e)$, and
the pulse is simple. Its end label is $R(p(1))$ and its peak differs
from $Z(b)$ by $O(\e)$.

To maximize the label at each phase let $p^+(s;b)$ solve
\begin{equation}\label{eq:max}
 \frac{\mathrm dp}{\mathrm ds}
 =\max_{u\in I}\frac{\e A_\e}{D_0+\e E_\e},\qquad p(0)=b .
\end{equation}
Scalar comparison and an invertible clock again give an attainable
maximum at every phase, so $R_\e(b)=R(p^+(1;b))$. At a highest
point of any competitor the pair $(b,s)$ lies arbitrarily close to
the compact set of unperturbed maximizing pairs for small $\e$, since
$p=b+O(\e)$. By the proof of Lemma~\ref{le:arcs}, $Q_b$ is bounded
below by a positive constant on the whole interval of labels from
$p(s)$ to $p^+(s;b)$ at that phase. Consequently
\[
 Z_\e(b)=\max_{0\le s\le1} Q(p^+(s;b),s).
\]
The flow of \eqref{eq:max} is increasing and uniformly bi-Lipschitz
in its initial label by Gronwall in both directions. Testing at an
old maximizing phase for small label increments and subdividing as
in Lemma~\ref{le:arcs} gives the bounds for $Z_\e$. Those for $R_\e$
follow by composition.

Flowing a short transverse segment through $p_0$ to the downcrossing
gives the initial strip by compactness, injectivity of the initial
arc and transversality. Label it by negative foot magnitude. At the
downcrossing its determinant is positive and hence positive throughout.
The same argument gives the time bound and $a_\e$.
\end{proof}

In both comparisons we may maximize $g$ for $f>0$ and minimize $g$
for $f<0$, with either choice for $f=0$. Below the section this
follows from $\chi_y>0$ in \eqref{eq:p}. Above it write
$D=\det(\mathcal P_p,\mathcal P_s)>0$. At fixed state the derivative
of $\dot p/\dot s$ with respect to the horizontal velocity is
$zf/(D\dot s^2)$ by inversion of the two columns. The rule thus
applies on the initial strip as well. It maximizes reach and need
not minimize time.

\subsection{Deleting an interval at repeated states}
After several small excursions a trajectory might leave the compact
region of Lemma~\ref{le:pass}. We show that it suffices to examine the
first missed pulse whose return fails to increase the entry magnitude.
For a first hit at $t_f$ let $n_\delta$ count the connected components
of $\{t\in[0,t_f]:z(t)>\delta\}$ other than the initial one, possibly
infinitely many. On trajectories consisting of the passages and pulses
just constructed this is the number of passages.

Figure~\ref{fig:deletion}(a) shows the two parts kept in the proof of
Theorem~\ref{th:cut}(2) as solid curves. In panel (b) the horizontal
coordinate on and below the section is $\xi$. The arrows on the
joining segment show the sign of $\dot z$. The dashed continuation
from $P'$ meets the lower arc at $M$. We delete the whole loop
$M\to U\to P'\to M$, including the solid arc from $M$ through $U$
to $P'$. A meeting on the upper arc also suffices.

\begin{figure}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 every node/.style={font=\small},
 flow/.style={postaction={decorate},decoration={markings,
    mark=at position #1 with {\arrow{Stealth}}}},
 kept/.style={ocean,very thick},drop/.style={copper,thick,dashed},
 vertex/.style={circle,fill=black,inner sep=1.35pt}]
 \begin{scope}[yshift=8mm]
  \draw[gray,->] (-2.64,0)--(2.72,0) node[right,black] {$y$};
  \draw[gray,->] (0,-2.51)--(0,.44) node[above,black] {$w$};
  \coordinate (F) at (.88,-1.64);
  \draw[kept,flow=.32] (-2.36,0) .. controls (-2,-1.48) and
    (-.97,-2.24) .. (0,-2.24) .. controls (.43,-2.24) and
    (.62,-2.09) .. (F);
  \draw[drop,flow=.35] (-1.09,0) .. controls (-.96,-1.21) and
    (-.52,-1.86) .. (0,-1.86) .. controls (.33,-1.86) and
    (.57,-1.78) .. (F);
  \draw[drop] (F) .. controls (1.14,-1.19) and
    (1.31,-.78) .. (1.43,0);
  \draw[kept,flow=.58] (F) .. controls (1.56,-1.34) and
    (2.11,-.86) .. (2.37,0);
  \foreach \x/\lab in {-2.36/{-x_{i-1}},-1.09/{-x_{j-1}},1.43/{b_i},2.37/{b_j}}
    \node[vertex,label=above:$\lab$] at (\x,0) {};
  \node[vertex] at (F) {};
  \node at (-2.08,-1.65) {$w_i$};
  \node at (-.46,-1.06) {$w_j$};
 \end{scope}
 \begin{scope}[xshift=64mm,yshift=-3mm]
  \coordinate (P) at (-2.35,0);
  \coordinate (Pp) at (-1.11,0);
  \coordinate (U) at (1.96,0);
  \def\low{(P).. controls (-1.98,-1.77) and (1.56,-1.77) .. (U)}
  \def\high{.. controls (2.59,1.86) and (-1.6,1.86) .. (Pp)}
  \fill[ocean!8] \low \high -- cycle;
  \draw[gray,dotted,thick] (-2.6,0)--(2.48,0) node[right,black] {$\delta$};
  \draw[gray,dash dot] (-2.6,1.88)--(2.48,1.88) node[right,black] {$H'$};
  \draw[kept,flow=.73] \low coordinate[pos=.43] (M);
  \draw[kept,flow=.43] (U) \high;
  \draw[thick] (P)--(Pp);
  \foreach \x in {-2.08,-1.77,-1.46}
    \draw[->] (\x,.28)--(\x,-.31);
  \draw[drop,flow=.52] (Pp).. controls (-.98,-.62) and
      (-.67,-.76) .. (M);
  \node[vertex,label=above left:$P$] at (P) {};
  \node[vertex,label=above right:$P'$] at (Pp) {};
  \node[vertex,label=below right:$U$] at (U) {};
  \node[vertex,label=below:$M$] at (M) {};
  \node[ocean] at (.47,.84) {missed pulse};
 \end{scope}
 \node at (0,-2.43) {(a) Singular passages};
 \node at (6.4,-2.43) {(b) Actual trajectory};
\end{tikzpicture}
\caption{Joining at equal growth and deleting between visits to $M$ (schematic).}
\label{fig:deletion}
\end{figure}


\begin{lemma}\label{le:delete}
There is a $\gamma>0$ independent of small $\e>0$, $H'$ near $H$
and the control such that every first hit of $H'$ satisfies at least
one of the following alternatives.
\begin{itemize}
\item After the initial descent it consists of passages from $K$ and
pulses from $J$ with strictly increasing passage inputs and a final
pulse stopped at the hit. Every passage costs at least $\gamma$.
\item One can delete an interval of slow time at least $\gamma$ and
still hit the target. A finite $n_\delta$ decreases strictly.
\end{itemize}
\end{lemma}
\begin{proof}
We locate the first possible failure of increase, prove a repeated
visit, and estimate the time and count saved by deletion.

\head{Step 1. The first decrease or equality}
All initial arcs miss for small $\e$ by $H>Z_0$ and the initial
strip. The first input is $a+O(\e)$. While inputs increase they are
at least $a/2$. After any miss from $J$ the new input is at most
$R(Z^{-1}(H'))+O(\e)<A_*$ by Proposition~\ref{pr:exact} and
Lemma~\ref{le:arcs}. Thus the passages so far have a uniform
positive lower duration by Lemma~\ref{le:pass}. Only finitely many
fit before a finite hit.

Let the first failure occur on a passage from $P$ at input $x$ to
an upcrossing $U$ at $b$, followed by a missed pulse ending at $P'$
at input $x'\le x$. For equality, $P'=P$ and we can delete the
whole interval. Otherwise $P'$ is strictly to the right of $P$ and
left of $U$. Indeed $x'\ge R(D(a/2))/2>0$ for small $\e$. By the
choice of $\sigma,\delta$ we have $f<0$ uniformly along $[P,P']$.

\head{Step 2. A return to the old path}
The two simple arcs $PU$ and $UP'$ have interiors on opposite sides
of the section and form a Jordan curve with $[P',P]$. Write $z=z_l(\xi)$
for the lower arc. The open strip
\[
 -x<\xi<b,\qquad z_l(\xi)<z<\delta
\]
lies inside the curve. For fixed such $\xi$, moving up from $z=0$
crosses the boundary once before $\delta$, through the graph.
At $P'$ the continuation enters this strip since $z_l(-x')<\delta$
and the crossing is downward. It cannot leave the domain across the
open joining segment, where the field points downwards. The maximum
height on the closed domain is on the boundary and is below $H'$.
To hit, the path must meet an old arc, including possibly an endpoint.
At such a meeting the states agree exactly. Translating the later
control to the earlier visit gives an admissible trajectory because
\eqref{eq:system} is autonomous and we impose no path constraints.

\head{Step 3. Uniform saving}
The return input $x'$ may lie below $a_-$, but
$x'\ge R(D(a/2))/2>6\sigma$. On $-A_*\le\xi\le-3\sigma$,
$0<z\le\delta$, \eqref{eq:end} gives $0<c\le p_\e\le C$ and $f<0$.
Measuring slow time from $P'$, we thus have
$\xi(\tau)\le-x'+C\tau<-5\sigma$ and $z(\tau)<\delta$ for
$0<\tau\le\sigma/C$. Any meeting in this interval is on the lower arc.
From that point the old path still takes at least $2\sigma/C$ in
slow time to reach $\xi=-3\sigma$ on its way to $U$. A later meeting
saves at least $\sigma/C$ after $P'$. For $P=P'$ the whole previous
passage is saved. Take $\gamma$ to be the smaller of $\sigma/C$
and the passage lower bound.

For a meeting on the lower arc, including its endpoints, deletion
removes the entire missed open pulse, as it does if $P=P'$. At an
interior point of the upper arc the two visits above the section
belong to different components separated by $P'$. Deletion joins
these components. At a revisit to $P'$ both crossings are downward,
so at least one whole component intervenes. No deletion creates a
new component.
\end{proof}

We can now test exact reachability by iterating the three maps in
Proposition~\ref{pr:exact}. Choose $b_-<\beta<b_+$ in the interior
of $J$. Since $Z(b_-)<H<Z(b_+)$, by \eqref{eq:maps} the interval
$(Z_\e(b_-),Z_\e(b_+))$ contains a fixed neighborhood of $H$ for
all sufficiently small $\e>0$. For $H'$ in that neighborhood the
unique inverse image $Z_\e^{-1}(H')$ lies in $(b_-,b_+)$. The
uniform lower Lipschitz bound gives
\[
 |Z_\e^{-1}(H')-\beta|\le C|H'-Z_\e(\beta)|
 \le C'(\e+|H'-H|).
\]
Set
\[
 \Phi_\e=R_\e\circ B_\e,\qquad t_\e=R_\e(Z_\e^{-1}(H')).
\]
Then $t_\e=x_H+O(\e+|H'-H|)$ by Proposition~\ref{pr:exact}.
By \eqref{eq:room} this entry magnitude lies in the interior of
$K$ after shrinking the height neighborhood. Strict order gives
$Z_\e(B_\e(x))\ge H'$ exactly when $\Phi_\e(x)\ge t_\e$.

\begin{theorem}\label{th:actual}
For all sufficiently small $\e>0$ and $H'$ near $H$, start at $a_\e$
and test $Z_\e(B_\e(x))\ge H'$ at each input. On a miss continue from
$\Phi_\e(x)$ if this exceeds $x$, and otherwise stop. Denote the first
success index by $k_\e(H')$, with $+\infty$ for no success, including
an infinite iteration without a hit.
\begin{enumerate}
\item $k_\e(H')$ is the minimum $n_\delta$ among all first hits. After
a first miss a hit is possible exactly when
\begin{equation}\label{eq:test}
 a_\e<t_\e,\qquad \min_{a_\e\le x\le t_\e}(\Phi_\e(x)-x)>0.
\end{equation}
\item Whenever reachable, $H'$ has a time minimizer. Every first hit
of cost less than $V_\e(H')+\gamma$, and every hit of least count,
satisfies the first alternative in Lemma~\ref{le:delete}.
\end{enumerate}
\end{theorem}
\begin{proof}
\parthead{1}
Repeated deletion terminates since each deletion saves at least
$\gamma$. Hence reachability implies a finite count, and any trajectory
of least count has increasing inputs as in Lemma~\ref{le:delete}.
By Proposition~\ref{pr:exact} its successive inputs and peaks cannot
exceed those of the iteration before success. A nonincreasing step
on a miss prevents a larger subsequent peak by monotonicity. All
maxima can be realized in succession. With $t_\e$ as the threshold
for the next entry, the argument of Theorem~\ref{th:cut}(1) gives
\eqref{eq:test}.

\parthead{2}
Deletion is impossible within the indicated strict time bound.
For fixed $\e$ take a minimizing sequence, eventually in the compact
regions of Lemma~\ref{le:delete} with bounded times. After rescaling
to $[0,1]$ the paths are equi-Lipschitz for this $\e$. Pass to a subsequence
with uniform state convergence and a weak star limit of $g(y,z,\e,u)$
in $L^\infty$.
The latter lies between the minimum and maximum along the limiting
path, since both bounds converge uniformly. It is realized by a
measurable control by the interval property and the selection argument
before Definition~\ref{def:chain}. Passage to the integral equations
gives a trajectory ending at $H'$ at the infimum time, with no earlier
hit by minimality.
\end{proof}


\section{The value and the limiting strategies}\label{sec:limits}

An extra passage can save time even when the first peak suffices
for reachability. To minimize over counts, we first compare times
with a small change in height. For convergence to the singular
minimum at a fixed height, only the counts in
Definition~\ref{def:forced} may require a further feasibility test.

\subsection{Comparison with a change of height}\label{sub:transfer}
Time translation has no uniform $L^1$ modulus over measurable
controls. Indeed, if $u$ alternates between $u_m$ and $u_M$ every
$h$ units of time on $[0,1]$, then
$\|u(\cdot+h)-u\|_{L^1(0,1-h)}=(1-h)(u_M-u_m)$ for $0<h<1$.
We keep the spatial control fixed and reconstruct its clock.

Fix $N$ and a compact subinterval of the interior of $K$. Consider
$n\le N$ passages with inputs in that subinterval, starting from
$p_0$ in the actual system or $a$ in the singular one. We compare
all $n$ passages, continuing past earlier hits if needed. In this
comparison hats denote actual quantities. Extend each spatial control $u_i$
measurably to $[-A_*,B_*]$ and set $v_i=1/G(\cdot,u_i)$.

To project an actual path, obtain the $u_i$ by Lemma~\ref{le:pass}.
Starting at $x_0=a$, recompute the positive zeros and returns
in \eqref{eq:balance} and \eqref{eq:chain} successively,
\[
 \int_{-x_{i-1}}^{b_i}Fv_i=0,\qquad
 x_i=R(b_i),\qquad T_i=\int_{-x_{i-1}}^{b_i}v_i .
\]
To lift a singular chain, choose realizing controls $u_i$ and run
each from the actual downcrossing with the clock in \eqref{eq:slow}.
Use any admissible controls on the initial descent and the pulses.

Let $\widehat T_i$ be the slow duration below the section and
$\widehat Z_i$ the maximum on the complete pulse from $\hat b_i$.
Initially $\hat x_0=a+O(\e)$. While both inputs lie in $K$,
Lemma~\ref{le:pass}, Proposition~\ref{pr:exact} and
Lemma~\ref{le:arcs} give
\[
 \begin{aligned}
 |\hat b_i-b_i|+|\widehat T_i-T_i|
   &\le C(\e+|\hat x_{i-1}-x_{i-1}|),\\
 |\hat x_i-x_i|+|\widehat Z_i-Z(b_i)|
   &\le C(\e+|\hat b_i-b_i|).
 \end{aligned}
\]
The common input margin thus permits induction up to $n$, with
errors $O_N(\e)$ in either direction. Including the initial descent
and the pulses, the elapsed slow time to the end of pulse $n$ is
$\sum_{i=1}^n T_i+O_N(\e)$.

If $H'$ is first hit on pulse $n$ at slow time $\tau_{\rm hit}$
and the pulse ends at $\tau_{\rm end}$, then
\[
 \max_{0\le t\le \tau_{\rm hit}/\e}z(t)=H'\le\widehat Z_n,\qquad
 0\le\tau_{\rm end}-\tau_{\rm hit}\le C\e .
\]
If $Z(b_n)\ge H'+d_1$ for fixed $d_1>0$, the remaining rise is at
least $d_1/2$ for small $\e$. Stopping on a different, earlier pulse
can save entire passage times.

\begin{theorem}\label{th:compare}
For each finite $T$ there exists $C_T$ such that for small $\e>0$ and
$H'$ near $H$, with $\rho=C_T\e$,
\begin{align}
 V(H'-\rho)&\le V_\e(H')+\rho &&\text{if }V_\e(H')\le T,
 \label{eq:project}\\
 V_\e(H')&\le V(H'+\rho)+\rho &&\text{if }V(H'+\rho)\le T.
 \label{eq:lift}
\end{align}
For $H_\e\to H$,
\begin{equation}\label{eq:bracket}
 V(H)\le\liminf V_\e(H_\e)\le\limsup V_\e(H_\e)\le W(H).
\end{equation}
For finite $V(H)$, $V_\e(H-C\e)\to V(H)$ for all sufficiently large
fixed $C$.
\end{theorem}
\begin{proof}
By Theorems~\ref{th:actual} and~\ref{th:cut} the minimizers on
the right of \eqref{eq:project} and \eqref{eq:lift} have at most
$T/\gamma$ and $T/c_0$ passages, respectively, under their indicated
bounds. Increasing inputs, the bounds after a miss and \eqref{eq:room}
give a common compact input interval in the interior of $K$ for
targets near $H$. Choose $C_T$ to cover both the time and full peak
errors there. Restrict $H'$ and $\e$ so the shifted targets stay
in this neighborhood.

For \eqref{eq:project}, a minimizer hitting on pulse $n$ has
$\widehat Z_n\ge H'$. Thus the projection has $Z(b_n)\ge H'-\rho$
and costs at most $V_\e(H')+\rho$ through passage $n$.
For \eqref{eq:lift}, a singular minimizer with $Z(b_n)\ge H'+\rho$
lifts to a path with $\widehat Z_n\ge H'$. Since the pulse starts at
$\delta<H'$, continuity gives a hit by the time of this maximum,
at cost at most $V(H'+\rho)+\rho$. In each direction stopping at
an earlier success can only lower the cost.

The function $V$ is nondecreasing and left continuous. Indeed for
targets increasing to $H$ with bounded values take minimizers of
bounded count. A limit at constant count satisfies \eqref{eq:lists}
and can be truncated at any earlier hit. Lower semicontinuity of
$C$ gives the assertion. Also $V(H+)=W(H)$. Every strict hit
reaches a higher target, and every hit of a higher target gives
a strict hit by truncation. Now use \eqref{eq:project}
along bounded subsequences for the lower bound, and \eqref{eq:lift}
with $T>W(H)$ if $W(H)<\infty$ for the upper bound. In the last
claim use \eqref{eq:lift} with $T>V(H)$ and $C\ge C_T$.
\end{proof}

\subsection{The cost of a maximal equality}
At a count in $\mathcal E(H)$ a small error in the balance need
not give a comparable error in time. The following modulus measures
how much the density can vary near zero. For $r\ge0$ set
\begin{equation}\label{eq:omega}
 \omega(r)=r+\inf_{\lambda>0}
 \left(\int_{\{|F|\le\lambda\}}d(y)\dd y+\frac r\lambda\right)
\end{equation}
on $[-A_*,B_*]$. This function is increasing and concave as an
infimum of affine functions with slopes at least one. It vanishes
at zero and tends to zero there by taking $\lambda=\sqrt r$ for
$r>0$. If $|F(y)|\ge c|y|^p$ near zero with $p>0$, then
$\omega(r)=O(r^{1/(p+1)})$ by taking $\lambda=r^{p/(p+1)}$.

\begin{lemma}\label{le:deficit}
Fix $n\in\mathcal E(H)$ and put $r=\e+|H'-H|$. For $\e>0$ and small
$r$, every trajectory in the first alternative of Lemma~\ref{le:delete}
hitting $H'$ on pulse $n$ has labels within $O(r)$ of the saturated
list at $H$. Its spatial density on each actual passage interval
differs from $v^*$ in $L^1$ by $O(\omega(r))$, and its cost is
$S_n+O(\omega(r))$.
\end{lemma}
\begin{proof}
Project all $n$ passages as in Section~\ref{sub:transfer} and
write $(x_i,b_i)$ for the recomputed labels. Since the complete
terminal pulse has $\widehat Z_n\ge H'$, we have
$Z(b_n)\ge H'-C\e\ge H-C'r$. The saturated exits $\bar b_i$ and
returns $\bar x_i$ dominate the projected ones by induction from
$\bar x_0=x_0=a$. Thus $\beta-Cr\le b_n\le\bar b_n=\beta$ by
Lemma~\ref{le:arcs}. For every $i$ we have
\[
 \bar b_i-b_i\ge B(\bar x_{i-1})-B(x_{i-1})
 \ge c(\bar x_{i-1}-x_{i-1})\ge0 .
\]
Together with the lower Lipschitz bound on $R$ this propagates the
terminal estimate backwards at fixed count. The projected intervals
satisfy \eqref{eq:balance} exactly, and
$N_1(\bar x_{i-1})=P_0(\bar b_i)$. Thus by \eqref{eq:maxv}
\begin{equation}\label{eq:deficit}
 \int_{-x_{i-1}}^{b_i}|F|\,|v_i-v^*|
       =N_1(x_{i-1})-P_0(b_i)=O(r).
\end{equation}
On $|F|>\lambda$ the unweighted integral is at most $Cr/\lambda$.
Elsewhere use $|v_i-v^*|\le d$ and take the infimum as in
\eqref{eq:omega}. Passing to the actual intervals changes the
integrals by $O(\e)$. The projected endpoints are within $O(r)$
of the saturated ones, so integration of the densities and the
time estimate in Section~\ref{sub:transfer} give the cost bound.
\end{proof}

Define a comparison cost from the reference height $H$ and the least
actual count $k_\e(H')$ in Theorem~\ref{th:actual},
\begin{equation}\label{eq:selected}
 \mathcal L_\e(H')=
 \begin{cases}
 \min\{W(H),S_{k_\e(H')}\},& k_\e(H')\in\mathcal E(H),\\
 W(H),&\text{otherwise}.
 \end{cases}
\end{equation}
Only the count in \eqref{eq:selected} requires the perturbed dynamics.
The next estimate is uniform on bounded time sublevels.

\begin{theorem}\label{th:select}
Fix finite $T$. For sufficiently small $r=\e+|H'-H|$, $\e>0$,
if either $V_\e(H')$ or $\mathcal L_\e(H')$ is at most $T$, both are
finite and
\begin{equation}\label{eq:select}
 |V_\e(H')-\mathcal L_\e(H')|\le C_T\omega(r).
\end{equation}
The error is $O_T(r)$ if $\mathcal E(H)$ is empty, if
$W(H)<\inf_{n\in\mathcal E(H)}S_n$, or if $\mathcal E(H)=\{k\}$
and $k_\e(H')\ne k$ with $W(H)<\infty$.
\end{theorem}
\begin{proof}
We prove a bound in each direction with only its own time restriction.

\head{Step 1. Recovering the comparison cost}
When $W(H)$ is finite, lift a minimizing list in \eqref{eq:strict}.
Its weakly increasing inputs have the required margins. At terminal
equality first increase the last exit by at least $Cr$ by
Lemma~\ref{le:slack}. For large fixed $C$, the lower Lipschitz
bound on $Z$ gives sufficient height for the lifted complete pulse
to reach $H'$ by Section~\ref{sub:transfer}. A fixed strict excess
suffices directly. Stopping at the first hit gives
\begin{equation}\label{eq:Wupper}
 V_\e(H')\le W(H)+O(r).
\end{equation}
If $k=k_\e(H')\in\mathcal E(H)$ with $S_k\le T$, its count is bounded
since an infinite $\mathcal E(H)$ has $S_k=k S_1$. Use the actual
maximal trajectory and Lemma~\ref{le:deficit} to obtain
$V_\e(H')\le S_k+O_T(\omega(r))$.

\head{Step 2. Bounding the time from below}
Suppose $V_\e(H')\le T$ and let $n$ be an optimal count, so
$n\le T/\gamma$. At a count $n\notin\mathcal E(H)$ we claim
\begin{equation}\label{eq:Wlower}
 W(H)\le V_\e(H')+O_T(r).
\end{equation}
The complete pulses satisfy $\widehat Z_i<H'$ for $i<n$ and
$\widehat Z_n\ge H'$. By Section~\ref{sub:transfer} the full
projection has $Z(b_i)\le H+Cr$ for $i<n$, $Z(b_n)\ge H-Cr$ and
$\sum_i T_i=V_\e(H')+O_T(\e)$. Every limit of its endpoint lists at fixed
count belongs to $\mathcal C_n(H)$. Near a limit with strict terminal
excess the projection already reaches strictly above $H$. At a
limit with terminal equality some exit lies below its upper bound
since $n\notin\mathcal E(H)$. By Lemma~\ref{le:slack} we can then
increase the last exit by a sufficiently large multiple of $r$ for
an extra cost $O(r)$. The lower Lipschitz bound on $Z$ gives a strict
hit. In both cases truncate at the first strict hit. A finite cover
of the compact set of limiting lists gives uniform constants.
This proves \eqref{eq:Wlower} and excludes such counts for small $r$
if $W(H)=\infty$.

For $n\in\mathcal E(H)$ the time is $S_n+O_T(\omega(r))$ by
Lemma~\ref{le:deficit}. If $\mathcal E(H)=\{n\}$, the earlier
maximal peaks stay strictly below $H'$ by \eqref{eq:maps}, so
$k_\e(H')=n$. If $\mathcal E(H)=\N$, then
$S_{k_\e(H')}\le S_n$. Thus in all cases
$\mathcal L_\e(H')\le V_\e(H')+O_T(\omega(r))$.

A bound $T$ on either cost now bounds the other by $T+1$ for small
$r$. Applying both steps with that enlarged bound gives
\eqref{eq:select}. In the three linear cases an optimal count in
$\mathcal E(H)$ is impossible for small $r$, in the second case by
the strict cost gap and \eqref{eq:Wupper}. Use \eqref{eq:Wlower}
and \eqref{eq:Wupper}.
\end{proof}

For the fixed target there is a necessary and sufficient condition
for convergence, even if the singular value has a right jump.

\begin{corollary}\label{co:criterion}
If $V(H)=W(H)$, then $V_\e(H)\to V(H)$ in the extended sense.
If $V(H)<W(H)$, let $k$ be the first count at which the singular
maximal iteration reaches $H$. Then
\begin{equation}\label{eq:iff}
 V_\e(H)\longrightarrow V(H)
 \quad\Longleftrightarrow\quad
 k_\e(H)=k\quad\text{for all sufficiently small }\e>0.
\end{equation}
In the gap case with $\mathcal E(H)=\{k\}$, the value tends to
$W(H)$ along any sequence on which the $k$th test fails.
For $\mathcal E(H)=\N$ the value is
$k_\e(H)S_1+o(1)$ on bounded counts and tends to infinity if
$k_\e(H)\to\infty$.
\end{corollary}
\begin{proof}
Use \eqref{eq:bracket} at equality of the two infima. In the gap
case $V(H)=S_k$ by \eqref{eq:closed}. Earlier maximal tests fail
for small $\e$ by the strict margins. For a singleton,
\eqref{eq:selected} gives $S_k$ or $W(H)$, and
Theorem~\ref{th:select} excludes even a bounded subsequence on misses
if $W(H)=\infty$. For $\mathcal E(H)=\N$ we have $k=1$, $W(H)=\infty$
and $S_j=jS_1$. Theorem~\ref{th:select} applies to bounded counts.
For any reachable target $V_\e(H)\ge\gamma k_\e(H)$ by
Theorem~\ref{th:actual}. These alternatives give both directions
of \eqref{eq:iff}.
\end{proof}

At a first maximal equality, $\Phi(a)>a$ implies $W(H)<\infty$
since the next maximal peak is strictly higher. If $\Phi(a)<a$,
the equality is on the first passage, $W(H)=\infty$, and a miss
on the first actual test gives unreachability for small $\e$ by
$\Phi_\e(a_\e)<a_\e$. The fixed point case permits further counts.

Call $H$ \emph{regular} if $V(H)<\infty$ and no optimizer is
saturated with terminal equality. This condition allows several
optimal counts.

\begin{corollary}\label{co:rates}
At a regular height $V$ is locally Lipschitz and
$V_\e(H')=V(H')+O(\e)$ uniformly for $H'$ in a neighborhood. The
estimate is uniform on compact sets of regular heights.
If $\mathcal E(H)=\{k\}$ and $S_k<W(H)<\infty$, the actual $k$th
maximal peak $H_{k,\e}=H+O(\e)$ satisfies
\[
 V_\e(H_{k,\e})=S_k+O(\omega(\e)),\qquad
 V_\e(H_{k,\e}+)=W(H)+O(\e).
\]
\end{corollary}
\begin{proof}
At a regular height $V(H)=W(H)$ by \eqref{eq:closed}, so $V$ is
continuous there. Take an optimizer at $h_1\le h_2$ near $H$.
All limiting lists as $h_1\to H$ are optimal at $H$ by bounded
count and lower semicontinuity. Near each limit the last peak either
already suffices for $h_2$ or can be increased to it at cost
$O(h_2-h_1)$ by Lemma~\ref{le:slack} and Lemma~\ref{le:arcs}.
A finite cover gives the Lipschitz bound. Apply \eqref{eq:lift}
on a smaller neighborhood and then \eqref{eq:project} with an
enlarged time bound. Compact sets require just a finite cover.

In the gap case the first $k-1$ maximal peaks stay strictly below
$H$, and \eqref{eq:maps} gives the peak displacement at count $k$.
Apply Theorem~\ref{th:select} at $H_{k,\e}$ and then its linear
bound on $(H_{k,\e},H_{k,\e}+\e)$. Take the right limit by
monotonicity.
\end{proof}

\subsection{Limits and recovery of strategies}
We describe convergence at the level of the spatial time densities.
When the value tends to the larger strict infimum a limiting list
may already have reached the closed target on an earlier pulse.

\begin{proposition}\label{pr:strategy}
Let $\e\downarrow0$, $H_\e\to H$ and $V_\e(H_\e)\to T_*<\infty$
along a sequence. First hits at times $V_\e(H_\e)+o(1)$ admit a
subsequence of constant count $n$ with convergent labels. The
spatial densities extended by $\ell$ converge weak star in
$L^\infty([-A_*,B_*])$ on this subsequence. On each passage the
elapsed time and growth in \eqref{eq:pass} converge uniformly on
the common interval to the corresponding limiting primitives.

The limiting endpoints belong to $\mathcal C_n(H)$. The limiting
densities realize them, minimize time on each passage and have total
cost $T_*$. If $T_*=V(H)$ the chain is a first-hit optimizer.
If $T_*>V(H)$ the endpoint list either minimizes \eqref{eq:strict}
or is saturated at a count in $\mathcal E(H)$.
\end{proposition}
\begin{proof}
Theorem~\ref{th:actual} gives a bounded count and inputs in a common
compact subinterval of the interior of $K$. Complete the last pulse
to measure its return and project with each density extended by
$\ell$. On a subsequence of fixed count with convergent labels, the
projected labels have the same limits by Section~\ref{sub:transfer}.
Since the earlier pulses miss and $\widehat Z_n\ge H_\e$, these
limits satisfy \eqref{eq:lists}.

Pass to a weak star subsequence of the densities. Their limits lie
between $\ell$ and $L$. The primitives of $v_i$ and $Fv_i$ converge
uniformly by equicontinuity, also with moving lower limits. Thus
the projected balances pass to the limit and the limiting densities
realize the endpoints. Lemma~\ref{le:pass} gives the
claimed convergence on the actual passages. The initial motion and
all pulse portions together take $O_n(1)$ fast time and $O_n(\e)$
slow time. Hence the sum of the limiting passage times is $T_*$.

At cost $V(H)$ an earlier hit or a cheaper passage is impossible.
If $T_*>V(H)$ and $n\notin\mathcal E(H)$, then
\[
 W(H)\le\sum_{i=1}^n C(x_{i-1},b_i)\le T_*\le W(H)
\]
by \eqref{eq:strict} and \eqref{eq:bracket}, using the limiting
endpoints. Thus the list minimizes \eqref{eq:strict} and each density
minimizes its passage time. At $n\in\mathcal E(H)$ there is only
one realizing density on each passage by \eqref{eq:maxv}.
\end{proof}

\head{Recovery}
Any singular optimizer can be recovered at $H-C\e$ for sufficiently
large fixed $C$. Lift its passages as in Section~\ref{sub:transfer}.
The last complete pulse reaches the shifted height, and the earlier
pulses still miss by strict margins. Stopping at the hit gives the
same count and limiting labels and densities.

For arbitrary $H_\e\to H$ the same argument applies with a strict
terminal excess. At equality with a nonmaximal exit, first apply
Lemma~\ref{le:slack} as in \eqref{eq:Wupper}. The change of endpoints
and the $L^1$ change of the extended densities are
$O(\e+|H_\e-H|)$. For a saturated optimizer ending at equality,
recovery at its count requires the corresponding maximal test to
succeed. Conversely, along parameters passing that test, the earlier
margins and Lemma~\ref{le:deficit} give recovery by the maximal path.
In all cases the costs tend to $V(H)$, so \eqref{eq:bracket} proves
near optimality.

Suppose now that $T_*>V(H)$. By \eqref{eq:bracket} and
\eqref{eq:closed}, $\mathcal E(H)\ne\varnothing$. If
$\mathcal E(H)=\N$, the least counts are eventually constant by
Theorem~\ref{th:select} since $S_n=nS_1$ and $W(H)=\infty$.
The maximal trajectories recover the limiting list in this case.
If $\mathcal E(H)=\{k\}$, then $T_*=W(H)>S_k$ and the $k$th
test eventually fails. Every
minimizer of \eqref{eq:strict} with any of its optimal densities
can then be lifted as in \eqref{eq:Wupper}. An earlier equality in
such a list can occur only at $k$, since any other prefix ending at
equality would already cost at least $W(H)$. The failed test excludes
an early hit there. This proves recovery at the given count.

Where the limiting density takes only $\ell,L$, convergence is strong
in $L^1$ by integrating the signed differences separately on the two
sets. With unique realization almost everywhere this implies convergence
of the spatial controls in measure by compactness of $I$ and continuity
of $G$. For whole passages the inverse clocks converge uniformly and
are uniformly bi-Lipschitz. Approximating the limiting control in
$L^1$ by continuous functions thus gives $L^1$ convergence also in
slow time on common intervals.

The weaker topology in Proposition~\ref{pr:strategy} is necessary.
Take $h=-1$, $g=u\in[1,2]$ and $f=F(y)$ smooth and odd, with
$0<F\le1$ on $y>0$ and $F=1$ on $y\ge1$. Then $R(b)=b$ and
$Z(b)=\int_0^b F$. Start at $(0,Z(4))$ and take $\beta=4.5$,
with margins \eqref{eq:room} obtained by increasing $B_*$.
For one passage $\Delta=1/4$ at $\beta$. Any measurable subset of length $1/2$
in $[-2,-1]$ may carry the full increment $d=1/2$, giving time $4.5$.
Larger exits cost more since the baseline and required mass both
increase. We have $P_1(D(4))=N_0(4)\ge1.5$ and $F\le1$, so
$D(4)\ge1.5$. Two or more passages of an optimizer would cost at
least $5.5$. Using the left halves of the $2^j$ equal
subintervals of $[-2,-1]$ gives optimal densities at pairwise
$L^1$ distance $1/4$. As $\beta<B(4)$ these lift to exact-target
near minimizers with vanishing $L^1$ modifications by
Lemma~\ref{le:slack}. Indeed the positive mass difference used in
that lemma is fixed throughout this family.

\subsection{When the least count diverges}
The least count can diverge through finite values as $\e\downarrow0$. To avoid iterating the errors of
Section~\ref{sub:transfer}, we compare costs at the inputs of the
maximal path. For $2\le k=k_\e(H')<\infty$ in
Theorem~\ref{th:actual}, set $X_0=a_\e$ and $X_{j+1}=\Phi_\e(X_j)$
for $0\le j<k$, continuing the last pulse.
Then $X_{k-1}<t_\e\le X_k$ and $l_j=X_{j+1}-X_j>0$.
Let
\[
 S(x)=\int_{-x}^0 L+\int_0^{B(x)}\ell,\qquad
 M_\e=\sum_{j=0}^{k-1}S(X_j),\qquad
 D_\e=\sum_{j=0}^{k-1}\omega(\e+l_j).
\]
Here $S(x)$ uses the singular time for just the next passage at
its largest exit.

\begin{proposition}\label{pr:many}
For all sufficiently small $\e>0$ and all $H'$ in a fixed neighborhood
of $H$ with $2\le k=k_\e(H')<\infty$, consider a first hit of count
$n$ at time $V_\e(H')+\eta$, $0\le\eta<\gamma$. With $v_i$ its
passage densities, the following estimates hold uniformly.
\begin{align*}
 |V_\e(H')-M_\e|&\le C D_\e,\qquad D_\e\le C k\,\omega(\e+1/k),\\
 0\le n-k+\sum_{i=1}^n\|v_i-v^*\|_{L^1}
     &\le C(D_\e+\eta),
\end{align*}
where each norm is on its actual passage interval.
Thus as $\e\to0$ and $k\to\infty$, $V_\e(H')/M_\e\to1$,
$n/k\to1$ and the average density distance tends to zero.
\end{proposition}
\begin{proof}
On an actual passage from $x$ to $b$, \eqref{eq:pass} gives
\begin{equation}\label{eq:weighted}
 \int_{-x}^b |F|\,|v-v^*|=N_1(x)-P_0(b)+O(\e).
\end{equation}
On the maximal path this is $O(\e)$ by \eqref{eq:maps}.
Splitting at $|F|=\lambda$ as in Lemma~\ref{le:deficit} bounds
the cost error per step by $C\omega(\e)$ including the pulse.
This gives the upper bound. Since $\sum l_j=X_k-X_0=O(1)$,
concavity and $\omega(Cs)\le\max(1,C)\omega(s)$ bound $D_\e$.

Let $\hat x_0,\ldots,\hat x_{n-1}$ be the increasing inputs of the
given path and $\hat b_n$ its last exit. For comparison append
$\hat x_n=R_\e(\hat b_n)$, the largest return from this exit.
The path need not realize this return. Since
$H'\le\widehat Z_n\le Z_\e(\hat b_n)$, we have $\hat x_n\ge t_\e$.
Moreover $X_0-C\e\le\hat x_0\le X_0$ and
$\hat x_{i+1}\le\Phi_\e(\hat x_i)$. For each $j<k$ choose the first step
$\hat x_i\le X_j<\hat x_{i+1}$. When $j\ge1$ necessarily $\hat x_i>X_{j-1}$
since $\Phi_\e(X_{j-1})=X_j$. Thus the chosen steps are distinct.
For the step assigned to $j$ with exit $b$ we have
\[
 X_j<\hat x_{i+1}\le R_\e(b)\le X_{j+1}.
\]
The inverse Lipschitz bound for $R_\e$ gives
$|b-B(X_j)|\le C(l_j+\e)$. Since $\hat x_i\le X_j$,
\eqref{eq:weighted} is at most $C(l_j+\e)$. Its unweighted
counterpart is at most $C\omega(l_j+\e)$ by the same splitting.
For $j\ge1$ the input error satisfies $0\le X_j-\hat x_i<l_{j-1}$.
For $j=0$ the increasing inputs and \eqref{eq:omega} give
\[
 0\le X_0-\hat x_i\le X_0-\hat x_0\le C\e\le C\omega(\e+l_0).
\]
Since the densities are bounded, accounting for both endpoints gives
a passage cost of at least $S(X_j)-C(\omega(l_j+\e)+l_{j-1})$,
with $l_{-1}=0$.
The remaining passages cost at least $\gamma$ each. Summing gives
\[
 V_\e(H')+\eta\ge M_\e-CD_\e+(n-k)\gamma .
\]
Use an optimizer for the lower value bound, then the upper value
bound to estimate $n-k$. The remaining $n-k$ norms are uniformly
bounded individually. Finally $M_\e\ge c k$ by the input bounds.
\end{proof}

The divergent-count regime occurs even with a multiplicative control.

\begin{example}\label{ex:many}
Let $h=-1$, $f=y^3$, $I=[1,2]$, $p_0=(0,1/4)$ and $H=4$.
Then $a=1$, $R(b)=b$, $Z(b)=b^4/4$ and $\beta=2$. Take
\[
 g=\frac{u(1+\rho y^3)}{\psi(y)},\qquad \rho=\eta\e .
\]
Here $\psi$ is smooth and positive, equal to $1$ for $y\le0$ and $2$
for $y\ge1/2$, with $\int_0^{1/2} y^3(\psi(y)-2)\dd y=0$. To obtain
$\psi$, add a suitable multiple of a nonzero nonnegative smooth bump
supported in $(0,1/2)$ to a smooth monotone interpolation.
At $\rho=0$, $N_1(x)=P_0(x)=x^4/4$ for $x\ge1/2$ in the input range.
Thus $\Phi(x)=x$ there and the singular target is unreachable.

First treat $\rho$ as an independent small parameter, denoting the
singular maps and masses by a superscript $\rho$. The margins hold
uniformly with $A_*=5/2$, $B_*=3$ for $|\rho|$ small. On a compact
neighborhood of $[1,2]$,
\[
 N_1^\rho(x)-P_0^\rho(x)
 =\rho\int_{-x}^x y^6 v^*(y)\dd y+O(\rho^2),
\]
where $v^*$ is the density \eqref{eq:maxv} at $\rho=0$ for a largest exit.
The coefficient is uniformly positive, so
$\Phi^\rho(x)-x\ge c\rho$ for small positive $\rho$. The proof of
\eqref{eq:maps} gives $|\Phi_\e^\rho-\Phi^\rho|\le C\e$ uniformly
since the signs, margins and smooth bounds are uniform. Fix
$\eta>C/c$ and set $\rho=\eta\e$. The actual increments are then
bounded above and below by positive multiples of $\e$. Since
$a_\e\to1$ and $t_\e\to2$, \eqref{eq:test} gives reachability and
both $k_\e(H)$ and $V_\e(H)$ have order $1/\e$ by
Proposition~\ref{pr:many}.
\end{example}


\section{The first maximal peak can change the limit}\label{sec:contact}

We now compute the test in Corollary~\ref{co:criterion} at a height
where the singular optimizer has just one passage. A conserved
quantity detects even an exponentially small miss. A signed change
of that same quantity distinguishes two polynomial systems with
identical singular dynamics.

\subsection{An exact height test}
We choose a symmetric fast flow so that the exit and return magnitudes
coincide. Let $F$ be smooth, odd and strictly increasing. Write
$E(y)=\int_0^y F$, using $E^{-1}$ on the nonnegative half-line.
Set
\[
 q=5/4,\qquad A=E(1),\qquad p_0=(0,A),\qquad H=qA,\qquad
 \beta=E^{-1}(H).
\]
For a smooth function $c$ of $\e$ consider
\begin{equation}\label{eq:family}
 \dot y=-z(1+2\e c(\e)z)+\e u,\qquad
 \dot z=zF(y),\qquad 1\le u\le q .
\end{equation}
Since $E(y)+z$ is constant on the unperturbed fast arcs,
$a=1$, $Z=E$ and $R(b)=b$. The exit bounds are
$D(x)=E^{-1}(E(x)/q)$ and $B(x)=E^{-1}(qE(x))$.
The margins \eqref{eq:room} hold for $A_*>\beta$ and $B_*>B(A_*)$.
By convexity $\beta\le q$ and $D(1)\ge1/q$. We claim that
\begin{equation}\label{eq:gap}
 \mathcal E(H)=\{1\},\qquad
 V(H)=S_1=1+\beta/q<2(1+D(1))/q\le W(H)<\infty .
\end{equation}
Indeed the first maximal exit equals $\beta>1$ and the second
exceeds $\beta$. Thus $\mathcal E(H)=\{1\}$ and $W(H)<\infty$.
Every strict hit requires at least two passages. A minimizing
sequence of first strict hits eventually costs less than $W(H)+c_*$.
On this tail Theorem~\ref{th:cut}(2) gives at least
$c_0=(1+D(1))/q$ on each passage, so $W(H)\ge2c_0$. Since
$S_1=1+\beta/q\le2<2c_0$, \eqref{eq:closed} gives $V(H)=S_1$.

For sufficiently small $\e>0$ the control $1$ on $y<0$ and $q$ on
$y>0$ maximizes the first peak by the sign rule following
Proposition~\ref{pr:exact}. Above the section $y$ decreases, and below it $y$ changes sign
only once since $\xi=y$ near zero and $|\chi-y|<\sigma/2$ elsewhere
for small $\delta$. This sign pattern holds for every control.
Write $s_\e$ for the trough height of the maximizing path and
$A_1$ for the maximum on its first complete pulse.

\begin{proposition}\label{pr:test}
For every sufficiently small $\e>0$, the first pulse in
\eqref{eq:family} can reach $H$ precisely when
\begin{equation}\label{eq:criterion}
 \e q\big(\log q-(q-1)c(\e) A^2\big)
       \ \ge\ (q-1)(s_\e+\e c(\e)s_\e^2).
\end{equation}
Here $s_\e\sim A e^{-A/\e-c(\e)A^2}$ as $\e\downarrow0$.
For $c(\e)\equiv c_\circ=\log q/((q-1)A^2)$ the exact value tends
to $W(H)$. With the smooth extension by $c_\circ$ for $\e\le0$ of
\begin{equation}\label{eq:flatc}
 c(\e)=c_\circ+e^{-A/(2\e)}\sin(1/\e),\qquad \e>0,
\end{equation}
the set of limit points is $\{V(H),W(H)\}$.
\end{proposition}
\begin{proof}
For constant $u$ the function
\[
 J_u(y,z)=E(y)+z+\e c(\e)z^2-\e u\log z
\]
is conserved. Thus $J_1(0,s_\e)=J_1(0,A)$. The trough is
exponentially small by the central estimate in Lemma~\ref{le:pass}.
In particular
$\log(s_\e/A)=-A/\e-c(\e)A^2+s_\e/\e+c(\e)s_\e^2$,
which gives the stated asymptotic for $s_\e$. Evaluating $J_q$ at
the switch and at the peak gives
\begin{equation}\label{eq:energy}
 J_q(0,A_1)=qJ_1(0,A)-(q-1)(s_\e+\e c(\e)s_\e^2).
\end{equation}
Since $A_1=H+O(\e)$ by \eqref{eq:maps}, both $A_1$ and $H$ lie
in a fixed compact interval in $(0,\infty)$ on which
$\partial_z J_q(0,z)=1+2\e c(\e)z-\e q/z>0$ for small $\e$.
Hence $A_1\ge H$ exactly when the right side of \eqref{eq:energy}
is at least $J_q(0,H)$. This gives \eqref{eq:criterion}. At $c=c_\circ$ the test
fails by the positive trough term alone. In \eqref{eq:flatc} the
oscillating term dominates it along sequences with sine $1$ and
$-1$, giving both signs. The conclusions follow from
Corollary~\ref{co:criterion} and \eqref{eq:gap}.
\end{proof}

The two smooth choices have identical jets at zero. For constant
$c>c_\circ$ the first peak falls short by an amount comparable to
$\e$ by \eqref{eq:energy}. Even after lowering the target by $o(\e)$
the limiting value is still $W(H)$ by Theorem~\ref{th:select}.
Thus the order of the height shift in Theorem~\ref{th:compare}
cannot in general be reduced.

\subsection{Two polynomial systems}
The discrepancy can also arise with no explicit $\e$ in $f,h,g$.
Specialize to $F(y)=y$, so $A=1/2$, $H=5/8$, $\beta=\sqrt q$, and
take
\begin{equation}\label{eq:pair}
 \dot y=-z+\e u\,m(y,z),\qquad \dot z=zy,\qquad
 m=1\quad\text{or}\quad m=1-yz+y^2z^2 .
\end{equation}
Both multipliers are positive and equal to one on the axis. To
evaluate the strict cost and later compare counts, we record the
one-passage formula of \cite[(40)--(42)]{BKS} in our notation.
For $F(y)=y$, $G(y,u)=u$, $1\le u\le M$, $M>1$, and
$x\le b\le\sqrt M\,x$,
\begin{equation}\label{eq:CQ}
 C_M(x,b):=M C(x,b)=Mx+b-\sqrt{(M-1)(Mx^2-b^2)} .
\end{equation}
Indeed the density is $1$ on $[-x,-s]$ and $1/M$ afterwards with
$(M-1)s^2=Mx^2-b^2$, by Proposition~\ref{pr:threshold}. Integrating
gives \eqref{eq:CQ}.

\begin{theorem}\label{th:pair}
With $u\in[1,5/4]$ and $p_0=(0,1/2)$, the first system in
\eqref{eq:pair} satisfies $V_\e(5/8)\to1+1/\beta=V(5/8)$.
For the second, writing $c_q(t)=C_q(1,t)/q$, we have
\begin{equation}\label{eq:Wpair}
 \lim_{\e\downarrow0}V_\e(H)=W(H)=
 \min_{1\le t\le \beta}\{c_q(t)+t c_q(\beta/t)\}>V(H).
\end{equation}
The minimum in \eqref{eq:Wpair} has a unique interior minimizer. For small $\e>0$ all
time minimizers have one passage in the first system and two in the
second.
\end{theorem}
\begin{proof}
We compute the common singular costs and then compare the exact peaks.

\head{Step 1. Cost after a miss}
The list of exits $1,\beta$ in \eqref{eq:strict} gives
$W(H)\le 2/q+S_1<3(1+1/\beta)/q=3c_0$. By \eqref{eq:gap} and
Theorem~\ref{th:cut}(2) strict minimizing sequences eventually use
two passages with first exit $1<t\le \beta$. The second cost increases
in its exit above $\beta$, and $\beta$ is feasible. Thus \eqref{eq:strict}
gives the minimum in \eqref{eq:Wpair}. The function $c_q$ is strictly
convex and its perspective $t c_q(\beta/t)$ is convex by averaging
ratios with weights proportional to $t$. The derivative of the sum
is $c_q'(t)+c_q(\beta/t)-(\beta/t)c_q'(\beta/t)$, tending to $-\infty$ and
$+\infty$ at the respective ends.

\head{Step 2. Sign of the height change}
For $m=1$ the test \eqref{eq:criterion} succeeds with $c=0$.
The maximizing controls for the other multiplier are unchanged
since $m\ge3/4$. On either constant-control part
\[
 \frac{\mathrm d}{\mathrm dt}(y^2/2+z-\e u\log z)
              =-\e u\,y^2z(1-yz).
\]
Let $I_-,I_+$ be the integrals of $y^2z(1-yz)$ in fast time before
and after the trough, from the start to the next maximal peak.
With $s_\e,A_1$ now denoting the heights for this multiplier,
the same combination as in \eqref{eq:energy} gives
\begin{equation}\label{eq:signed}
 A_1-H-\e q\log(A_1/H)=
 \e q(\log q-I_--I_+)-(q-1)s_\e .
\end{equation}
On the positive part $I_+\ge0$. Indeed $z\le H+O(\e)$ and
$y\le \beta+O(\delta)+O(\e)$ below the section by \eqref{eq:foot} and
\eqref{eq:maps}. Above it $y$ decreases. We may take $\delta$ small
since $\beta H<1$. On the negative part the integrand is at least $y^2z$.
Over each fixed initial fast time interval the path tends to the
unperturbed descent, with $\dot y=-z$ and $y\to-1$ as $t\to\infty$.
The trough time tends to infinity. First integrating on fixed
intervals and then increasing their lengths gives
$\liminf I_-\ge\int_{-1}^0 y^2\dd y=1/3>\log q$.
Since $A_1\to H$, \eqref{eq:signed} implies $A_1<H$.

Corollary~\ref{co:criterion} now gives both limits. In the first
system Proposition~\ref{pr:strategy} and \eqref{eq:gap} exclude all
other optimal counts for small $\e$. In the second the first pulse
always misses. Three passages of an optimizer would already cost
at least $3c_0-O(\e)$ by increasing inputs and Lemma~\ref{le:pass},
contrary to Step~1.
\end{proof}

\subsection{Time saved when the first peak is attainable}
For $c=0$ in \eqref{eq:family}, the maximal first peak exceeds the
target. The controller can spend part of this excess to go faster
where $F$ is small. An estimate using the energy on each side gives
a single formula for power and flat zeros.

\begin{proposition}\label{pr:gain}
For \eqref{eq:family} with $c=0$, put $d_0=1-1/q$. Then
\begin{equation}\label{eq:gain}
 V_\e(qA)=S_1-d_0 E^{-1}(\e\log q/d_0)+O(\e).
\end{equation}
\end{proposition}
\begin{proof}
We first bound the possible gain over all measurable controls,
then realize it to the indicated precision with one switch.

\head{Step 1. A bound for any optimizer}
By \eqref{eq:gap}, \eqref{eq:criterion} and
Proposition~\ref{pr:strategy} an optimizer uses one passage for
sufficiently small $\e$. On its negative part $J_1$ decreases by
$I_-=\e\int |F(y)|(u-1)\dd t$, where the integral runs from the
start to the trough and $\dot J_1=\e F(y)(u-1)$. On the positive part $J_q$ is nonincreasing
since $\dot J_q=\e F(y)(u-q)$. If $s$ is the trough height, then
\[
 H-\e q\log H\le J_q\big|_{\rm hit}
 \le q(J_1(0,A)-I_-)-(q-1)s,\qquad I_-\le\e\log q.
\]
During the passage on $[-\sigma,0]$, $\xi=y$ increases with slow speed
$u-z/\e>0$. For $h_1=1-1/u$ on this interval we obtain
\begin{equation}\label{eq:budget}
 \int_{-\sigma}^0 |F| h_1
 \le \int_{-\sigma}^0 |F|\,\frac{u-1}{u-z/\e}\dd y
 \le I_- .
\end{equation}
Among reductions $0\le h_1\le d_0$ of mass $m_1=\int h_1$,
the smallest left side in \eqref{eq:budget} is
$d_0 E(m_1/d_0)$, obtained by filling the interval adjacent to zero.
Indeed the difference between any such reduction and this choice,
multiplied by $|F|-F(m_1/d_0)$, is nonnegative. Hence $m_1\le d_0 l$ with
$l=E^{-1}(\e\log q/d_0)$. For $\xi<-\sigma$ the gain is $O(\e)$
by \eqref{eq:weighted}, the endpoint estimates of
Lemma~\ref{le:deficit} and the lower bound on $|F|$ there. On the positive side $v^*=\ell$. By \eqref{eq:pass} the time is
therefore at least $S_1-d_0 l-O(\e)$.

\head{Step 2. A switch near zero}
Use $u=1$ up to $y=-l'$ on the increasing central part, where
$l'=(1-\e)l$, and then $u=q$. The switch height $s'$ is exponentially
small by Lemma~\ref{le:pass}. The loss of $J_q$ relative to
$qJ_1(0,A)$ is $(q-1)(E(l')+s')$. As
$E(l')\le(1-\e)E(l)$ by convexity, this loss is less than
$\e q\log q$ for small $\e$. The balance changes from the maximal
one by $d_0 E(l')=O(\e)$, so the exit is $\beta+O(\e)$ and the
maximum on the complete pulse is $H+O(\e)$. Comparing with
$J_q(0,H)$ as in \eqref{eq:energy}, we find that this maximum
exceeds $H$. Stopping at the hit gives time $S_1-d_0 l'+O(\e)$ by
\eqref{eq:pass} and the $O(\e)$ slow duration of the pulse.
Since $l-l'=O(\e)$ this proves \eqref{eq:gain}.
\end{proof}

For $F(y)=y^p$, $p$ a positive odd integer, $S_1-V_\e(qA)$ is asymptotic to
$((p+1)d_0^p\e\log q)^{1/(p+1)}$. Thus the exponent from
\eqref{eq:omega} is sharp. For
$F(y)=\sgn(y)\exp(-1/|y|^\alpha)$ off zero, $F(0)=0$, $\alpha>0$,
the gain is asymptotic to $d_0(\log(1/\e))^{-1/\alpha}$. Indeed
$\eta l F((1-\eta)l)\le E(l)\le l F(l)$ for $0<\eta<1$. Take
logarithms and then let $\eta\downarrow0$.

Even at regular heights the linear order cannot be improved for
the whole class. For a regular height with positive value, multiply
the right side of \eqref{eq:system} by $1+\e$. The singular data are unchanged,
and time rescaling divides the actual value by $1+\e$ since arbitrary
time controls are allowed. The two errors cannot both be $o(\e)$.


\section{Two optimal counts at a regular height}\label{sec:tie}

A change in optimal count can occur while the exact values still
converge locally uniformly. We exhibit two minimizing slow strategies
for the model in \cite[(7)]{BKS} with its constant $b$ set to one.
We then prove that both counts are optimal at a common nearby height
for each sufficiently small positive parameter.

\subsection{The first change of count}
We fix the entry and vary the target in the system
\begin{equation}\label{eq:toy}
 \dot y=\e u-z(1+y),\qquad \dot z=zy,\qquad
 1\le u\le9,\qquad a=1/100 .
\end{equation}
On $y>-1$ the fast first integral is $z+y-\log(1+y)$. Set
\[
 E_+(b)=b-\log(1+b),\qquad E_-(x)=-x-\log(1-x).
\]
From $p_0=(0,E_-(a))$ the first entry is $a$. We have $Z=E_+$,
$R=E_-^{-1}\circ E_+$ and $B(x)=3x$. Put $P=R^{-1}$.
For $P(a)<\beta\le3a$ the height $E_+(\beta)$ exceeds $E_-(a)$,
and \eqref{eq:room} holds with $R(\beta)<A_*<1$ and $B_*>3A_*$.

\begin{proposition}\label{pr:toy}
There is exactly one $\beta_c\in(P(a),3a)$ where both one and two
passages are optimal for the singular problem. Below it in this
interval only one passage is optimal. Above it through $3a$ only
two are optimal. Each optimal count determines a unique slow control up to null
sets. The height $H_c=E_+(\beta_c)$ is regular.
\end{proposition}
\begin{proof}
We compare expanding passages, exclude counts above two, and locate
the crossing of the two remaining costs.

\head{Step 1. Feasible candidates}
Since $E_-(x)>E_+(x)$ on $(0,1)$, $P(x)>x$ and $R(b)<b$.
By Theorem~\ref{th:cut} every nonterminal exit on an optimum exceeds
its input magnitude. The last input is less than $R(\beta)$, so the
last exit must equal $\beta$ by strict increase of $C_9$ in
\eqref{eq:CQ} for $b\ge x$. For counts one and two it thus suffices to compare the scaled
one-passage cost with a minimum over a closed interval of first exits,
\begin{equation}\label{eq:two}
 \begin{aligned}
 U_1(\beta)&=C_9(a,\beta),\qquad
 U_2(\beta)=\min_{P(a)\le t\le\beta}J(t,\beta),\\
 J(t,\beta)&=C_9(a,t)+C_9(R(t),\beta).
 \end{aligned}
\end{equation}
Both individual passages in $J$ are feasible since
$\beta\le3a\le3R(t)$ and $R(t)<t\le\beta$. A first exit below $P(a)$
would violate the strict order of optimal inputs. At $P(a)$ the
input repeats, while at $\beta$ the first pulse already hits.
These endpoints of the closed interval cost strictly more than $U_1$. Differentiation of
$E_+(P(x))=E_-(x)$ gives
\[
 P'=\frac{x(1+P)}{(1-x)P},\qquad
 P''=\frac{1+P}{P(1-x)^2}\left(1-\frac{x^2}{P^2}\right)>0 .
\]
Hence $R$ is concave. For $x\le b\le3x$, $C_9$ is jointly convex
as a perspective, strictly convex in $b$ and decreasing in $x$ for
$x<b$ by \eqref{eq:CQ}. Thus $J$ is strictly convex in $t$.
Proposition~\ref{pr:threshold} gives a unique density and control
at each pair of endpoints.

\head{Step 2. Longer paths}
The tangent bound for the square root as a function of $b^2$ at
$b=x$ gives $C_9(x,b)\ge 2b+(b-x)^2/(2x)$. For an optimum with
$m\ge3$ passages the scaled cost minus $2\beta$ would be at least
\begin{equation}\label{eq:long}
 2(m-1)a+\frac{(\beta-a)^2}{2(a+(m-1)\beta)} .
\end{equation}
Indeed, earlier exits exceed $a$, the sum of $b_i-x_{i-1}$ is at
least $\beta-a$ since $R(b)<b$, and Cauchy--Schwarz applies with
weights $x_{i-1}$.

Differentiating \eqref{eq:CQ} for $x<b<3x$ gives
\begin{equation}\label{eq:slope}
 \partial_b C_9(x,b)=1+8b/\sqrt{8(9x^2-b^2)}>2,
\end{equation}
since $64b^2-8(9x^2-b^2)=72(b^2-x^2)>0$. Thus $C_9(x,b)-2b$
increases with $b$ on $[x,3x]$ by continuity. For $\beta\le2.8a$
the one-passage excess is at most $C_9(a,2.8a)-5.6a<4a$.
For $\beta\ge2.8a$ use $t=1.5a$. We have
$1.48a<R(t)<t$, since for $x=1.48a$,
\[
 E_-(x)\le x^2/2+x^3/(3(1-x))<t^2/2-t^3/3\le E_+(t)
\]
by integrating $s/(1\mp s)$. Hence $P(a)<t$. Decreasing the input
$R(t)$ to $1.48a$ increases the second passage cost. Increasing
the exit from $\beta$ to $3a$ can only increase its excess. Thus
\[
 J(t,\beta)-2\beta\le C_9(a,t)+C_9(1.48a,3a)-6a<4.22a.
\]
For the last bound use $\sqrt{54}>7.348$ and
$\sqrt{53568/625}>9.257$ after dividing by $a$.
For $m=3$, \eqref{eq:long} is at least $(4+1.8^2/14)a>4.22a$
in this upper range, and for $m\ge4$ it exceeds $6a$.

\head{Step 3. The crossing}
The minimum defining $U_2$ is continuous by affine parametrization
of its interval on $[0,1]$. Near $P(a)$ it exceeds $U_1$, whereas
at $3a$ it is less than $10.22a<12a=U_1(3a)$. At any equality its
minimizer is interior, so $R(t)>a$. For fixed $b$ the derivative
in \eqref{eq:slope} decreases strictly with $x$ in the interior.
Keeping this $t$ fixed and increasing $\beta$ therefore decreases
$J(t,\beta)-U_1(\beta)$ strictly, with continuity up to $3a$.
This proves the unique crossing. Since $\beta_c<3a$, neither list
is saturated at equality.
\end{proof}

In particular $P(R(\beta_c))=\beta_c<3R(\beta_c)$. The ratio
$P(x)/x$ increases strictly by strict convexity and $P(0+)=0$.
Its limits are $1$ at zero, since $E_\pm(s)\sim s^2/2$, and infinity
at $1$ since $E_-(1-)=\infty$. Hence there is a unique positive
fixed point $x_*=R(3x_*)$, and $R(\beta_c)<x_*$. In the signed
coordinates of \cite[Section~4.2.3]{BKS} this reads
\[
 y^{\rm stop}=-R(\beta_c)>-x_*=y_\infty^{\rm cycle}.
\]
Thus the optimal list of exit ratios $\lambda_i=b_i/x_{i-1}$
up to first hit need not be unique in this regime. At $H_c$ the
two lists have lengths one and two, each with a unique slow control.

\head{Rational enclosure}
Rational interval arithmetic applied to \eqref{eq:two} locates the
crossing of Proposition~\ref{pr:toy} within the bounds
\begin{equation}\label{eq:bracketnum}
 \begin{aligned}
 0.02912605098138&<\beta_c<0.02912605098139,\\
 0.00041610310762&<H_c<0.00041610310763 .
 \end{aligned}
\end{equation}
Let $\beta_-,\beta_+$ denote the bounds on $\beta_c$ in \eqref{eq:bracketnum}
and set $t_-=0.01438335576936$, $t_+=0.01438335576939$.
At each of $\beta_\pm$ the check gives
$J_t(t_-,\beta)<0<J_t(t_+,\beta)$. At $\beta_-$ the tangent at $t_-$
evaluated at $t_+$ exceeds $U_1$ by more than $5.15\cdot10^{-14}$.
At $\beta_+$ the value at $t_-$ is below $U_1$ by more than
$3.67\cdot10^{-14}$. Indeed, the derivative signs bracket the
minimizer, and the decreasing tangent bounds $J$ from below
throughout that bracket. The trial at $t_-$ bounds the minimum
from above.

The calculation uses \eqref{eq:slope},
$\partial_x C_9=9-72x/\sqrt{8(9x^2-b^2)}$ and
$R'(t)=t(1-R(t))/((1+t)R(t))$. Enclose $R(t_\pm)$ by bisection on
$[0,t_\pm]$ to width $10^{-27}$ using the series for $\log(1\pm s)$
through degree 32 with remainder bounded by $s^{33}/(33(1-s))$ for
$0\le s\le0.03$. Bound square roots by integer squaring on the grid
$10^{-28}\mathbb Z$. The same series encloses $E_+(\beta_\pm)$.
The accompanying reproducibility archive contains the calculation
in \texttt{checks/certify.py} and the interval bounds in
\texttt{evidence/transition.json}.

\subsection{Coexistence for positive parameter}
Corollary~\ref{co:rates} gives a linear time estimate around $H_c$.
To conclude that two counts are simultaneously optimal we also need
to know that the optimal count cannot change by a jump of the actual
value. Here we can increase the last exit by changing the last
passage alone.

\begin{theorem}\label{th:tie}
For each sufficiently small $\e>0$ there exists a height
$H_\e=H_c+O(\e)$ for \eqref{eq:toy} at which the optimal counts
are exactly one and two.
\end{theorem}
\begin{proof}
We first separate the costs outside an $O(\e)$ interval about
$H_c$ and then prove closedness of the sets of heights for each
optimal count.

\head{Step 1. Localization}
Consider $|H'-H_c|\le\sqrt\e$ and write $\beta=E_+^{-1}(H')$.
By Corollary~\ref{co:rates} the values tend uniformly to $V(H_c)$.
Every sequence of optimizers has a subsequence converging as in
Proposition~\ref{pr:strategy} to one of the two lists at $H_c$.
Consequently for all small $\e$ only counts one and two can be
optimal. The last exit stays a fixed positive distance below
$B_\e(x)$ at its input $x$, since the limiting last input is at least
$a$ and $\beta_c<3a$. For count two the first exit stays in a
compact subinterval of $(P(a),\beta_c)$.

If count $n$ is optimal at $H'$, project such a path as in
Section~\ref{sub:transfer}. The continued last pulse reaches at
least $H'$, so $Z(b_n)\ge H'-C\e$ and $b_n\ge\beta-C'\e$
for the projected exit. If $b_n<\beta$, apply Lemma~\ref{le:slack}
on the last passage alone to reach $\beta$ or more for an extra
cost $O(\e)$. Earlier exits retain their strict margins. Thus
\eqref{eq:two} bounds the resulting singular cost below by
$U_n(\beta)/9$, and we obtain
\[
 U_n(\beta)/9-O(\e)\le V_\e(H')\le
 \min(U_1(\beta),U_2(\beta))/9+O(\e)
\]
uniformly, the upper bound following from Corollary~\ref{co:rates}.
Now $U_2'(\beta_c)=\partial_b C_9(R(t_c),\beta_c)$ at the unique
minimizing $t_c$. Indeed nearby minimizers tend to $t_c$ and stay
interior. Comparing the change of $J$ at the old and new minimizers
squeezes the difference quotient between quantities with this limit.
By \eqref{eq:slope}, $U_1'(\beta_c)>U_2'(\beta_c)$. Since
$E_+'(\beta_c)>0$, for large fixed $L_0$ only count one is optimal
at $H_c-L_0\e$ and only count two at $H_c+L_0\e$.

\head{Step 2. Closedness at fixed parameter}
Fix small $\e$ and an optimizer in this last height interval.
Its final phase belongs to a neighborhood where $Q_b>0$ on the
terminal strip. Otherwise a sequence with $\e\to0$ would give a
phase at height $H_c$ on the limiting arc from $\beta_c$ outside
such a neighborhood, contradicting Lemma~\ref{le:arcs}.

On the last passage, extend the spatial control $u(\xi)$ and replace
it by $(1-\theta)u(\xi)+\theta u^*(\xi)$, where $u^*$ is $1$ on
$\xi<0$ and $9$ on $\xi>0$. At $\theta=1$ this realizes \eqref{eq:min} since $p_\e$ increases
strictly in $u$ and $f=y$ has the sign of $\xi$ by
\eqref{eq:foot} and $\xi=y$ in the center. For $0<\theta<1$ the right
side of \eqref{eq:slow} for $w$ decreases weakly at the old state,
strictly on a set of positive measure. Indeed, if $u$ agreed with
$u^*$ almost everywhere the old exit would be $B_\e(x)$. Scalar comparison gives continuation up
to the old exit. Let $K_\theta(\xi,w)$ be the new right side
and write $w_\theta$ for its solution. The difference satisfies
\[
 (w_0-w_\theta)'=a_\theta(\xi)(w_0-w_\theta)
       +K_0(\xi,w_0)-K_\theta(\xi,w_0)
\]
with $a_\theta$ the bounded divided difference of $K_\theta$ in $w$
for fixed $\e$, set to zero at coinciding values. The last difference
has positive integral and is nonnegative almost everywhere, so
$w_\theta<0$ at the old exit. The new exit is strictly larger.
As $\theta\downarrow0$, continuous dependence and transversality give
convergence of exits and times.

Use the old phase control on the last pulse. By strict order of the scalar equation
$\mathrm dp/\mathrm ds=\dot p/\dot s$ in \eqref{eq:strip} and
positivity of $Q_b$, its height at the old final
phase increases for small $\theta>0$, and the time to that phase
converges to the old time. This proves right continuity of $V_\e$
by monotonicity. For a sequence of heights tending to any height
in the interval, the compactness argument of Theorem~\ref{th:actual}
gives lower semicontinuity. Thus the value is continuous. A limit of
optimizers of one fixed count is optimal and retains that count.
Indeed the limit crosses the section transversely by
Theorem~\ref{th:actual}. Outside small neighborhoods of its finitely
many crossings it stays a positive distance from the section. On
those neighborhoods $\dot z=zf$ has the same strict sign also on
the approximating paths by uniform state convergence. Thus each count
is optimal on a closed set of heights. The two sets cover the interval
and each contains an endpoint, so they intersect.
\end{proof}


\section*{Disclosure}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.



\end{document}